\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,array,tabularx}
\usepackage[sc]{mathpazo}
\usepackage[a4paper,margin=25.5mm,top=25mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,titlesec,fancyhdr,caption,enumitem,placeins}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{calc,patterns,positioning}
\definecolor{ink}{HTML}{18394C}
\definecolor{teal}{HTML}{00675F}
\definecolor{ochre}{HTML}{A74813}
\definecolor{muted}{HTML}{4E626C}
\definecolor{line}{HTML}{BDC9CC}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Second-order bias and calibration in high-dimensional tests of regression similarity},pdfauthor={Wentao Meng (contributor)}}
\setlist[itemize]{nosep,leftmargin=1.5em}
\setlist[enumerate]{leftmargin=1.7em,itemsep=2pt,topsep=3pt}
\counterwithin{equation}{section}
\titleformat{\section}{\color{ink}\large\bfseries}{\thesection}{.62em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .8ex minus .2ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .6ex minus .2ex}{.65ex}
\titlespacing*{\paragraph}{0pt}{1.3ex plus .5ex minus .2ex}{.5em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{cor}{Corollary}
\newtheorem{prop}{Proposition}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\PH}{PHTZ}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\tabnote}[1]{\par\smallskip\begin{minipage}{.99\linewidth}\footnotesize #1\end{minipage}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\op}{o_{\mathrm p}}
\newcommand{\Op}{O_{\mathrm p}}
\newcommand{\plimto}{\xrightarrow{\mathrm p}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\hpsi}{\widehat\psi}
\newcommand{\hs}{\widehat\sigma}
\newcommand{\hd}{\widehat d}
\newcommand{\htheta}{\widehat\theta}
\newcommand{\LL}{T_{\mathrm L}}
\newcommand{\CC}{T_{\mathrm C}}
\newcommand{\AAda}{T_{\mathrm A}}
\newcommand{\JJ}{T_{\mathrm J}}

\newcommand{\Ga}{\mathcal N}
\newcommand{\pois}{\operatorname{Pois}}
\newcommand{\bi}{\operatorname{Bin}}

\newcommand{\zval}{z_{.95}}
\newcommand{\pbar}{\overline\Phi}
\newcommand{\sd}{\sigma_n}
\begin{document}
\thispagestyle{plain}
\begingroup
\noindent{\color{teal}\small\sffamily\bfseries HIGH-DIMENSIONAL INFERENCE\hfill PREPRINT}\par
\vspace{2.8mm}
\noindent{\raggedright\fontsize{17.8}{21.5}\selectfont\bfseries\color{ink}
Second-order bias and calibration in\\
high-dimensional tests of regression similarity\par}
\vspace{1.8mm}
\noindent{\color{ink}\textbf{Wentao Meng}\quad
{\small\sffamily Contributor\hfill\href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}}\par
\vspace{1.8mm}
\noindent{\color{ink}\rule{\linewidth}{.7pt}}\par
\endgroup
\begingroup\small
\noindent\textbf{Abstract.}
Can a test of regression similarity fail after correct variable selection and accurate estimation of its standard error? We study the squared distance between two fitted regressions. For samples with the same covariate law, global SCAD fits on a convex parameter ball recover the two unknown supports. The true distance stays at a fixed positive tolerance, but its first-order variance tends to zero through positive values. A quadratic bias can then drive the rejection probability of a nominal \(5\%\) test to one, even though both the sampling variance and its estimate are asymptotic to the first-order variance. This occurs with Gaussian errors under squared loss and with Bernoulli logistic likelihood. We derive a trace correction and give a finite-sample binomial test for binary responses. A separate example isolates the effect of sample splitting. In an ordinary Gaussian linear model with identity design covariance and first-order variance \(16\), the full-sample normal approximation holds. Recomputing the SCAD penalty on each half changes the limiting rejection probability at a fixed interior null distance to \(10.76\%\), despite correct selection in every fit with probability tending to one. We give sufficient conditions for normal calibration and distinguish these mechanisms from failure of the scalar Lindeberg condition.
\par\smallskip
\noindent\textbf{Keywords.} Two-sample testing, SCAD, quadratic functional, sample splitting, studentization.
\par\noindent\textbf{MSC 2020.} 62F05, 62F03, 62J07, 62J12.
\par\endgroup

\section{When is a positive discrepancy enough?}

A source population may be useful for prediction even when its regression function differs slightly from the target regression. Peng, Huang, Tan and Zhu \cite{peng} propose testing whether the squared prediction discrepancy lies within a tolerance, together with checks of both regression models. We study the normal approximation that calibrates their test. We use \PH{} for the authors' public version~1 and prefix its equation and theorem numbers with \PH{}.

Our first example keeps the discrepancy exactly at one. The true contrast is nearly orthogonal to every unit vector in the span of the two active regression gradients. Thus a small change of the coefficients has little first-order effect on the distance. Squaring the fitted difference still adds the prediction error of every active direction. This contribution is negligible at the usual root-sample-size scale and can be arbitrarily large in standard-error units. Accurate variable selection and accurate estimation of the variance can coexist with this bias.

Noise corrections for squared norms have a long history. Laurent and Massart \cite{lm} study quadratic functionals in Gaussian models. Chen and Qin \cite{cq} remove diagonal terms in a high-dimensional two-sample means test. Here the regressions and the empirical distribution used to evaluate their distance are fitted on the same observations. We compute the distinct second-order terms in the sampling variance and in the proposed variance estimator, and identify precisely which assumptions permit a shift in the center. Table~\ref{tab:map} separates this mechanism from failures caused by large individual scores.

A separate question arises at a fixed distance strictly below the tolerance.
The adaptive rule then uses the difference of two half-sample estimates
divided by a full-sample scale. In Section~\ref{sec:splitSCAD} we exhibit
a Gaussian linear model in which all fits select the correct variable,
but the same tuning rule puts the full fit and the half fits in different
parts of the SCAD penalty. The discrepancy has first-order variance~16
on the full-sample scale. The two half fits respond more strongly to noise.

\subsection{The target and the stated hypotheses}
The two samples are independent, with independent identically distributed observations within each group. Write \(P_l\) and \(\mathbb P_l\) for expectation and empirical averaging in group \(l=0,1\). Set \(n=n_0+n_1\), \(\pi_l=n_l/n\), and let \(F=\omega_0P_0+\omega_1P_1\) act on functions of the covariates, with positive weights summing to one. Let \(\theta_l\) minimize the population risk and equal the true coefficient under correct specification. The target and its plug-in estimate are
\begin{equation}\label{eq:d}
 \psi(x)=g_0(x\T\theta_0)-g_1(x\T\theta_1),\qquad
 d=F\psi^2,\qquad \hd=\sum_l\pi_l\mathbb P_l\hpsi^2 .
\end{equation}
Here \(\hpsi\) replaces each \(\theta_l\) by the penalized estimate in \PH{} (3). The similarity null is \(0<d\le\Delta\). Our main examples take \(n_0=n_1=m\), \(\pi_l=\omega_l=1/2\) and use upper-tail tests. We write \(\pbar=1-\Phi\) for the standard normal survival function and \(z_u=\Phi^{-1}(u)\).

\begin{table}[htbp]
\centering\small
\caption{Scope of the results. Rejection probabilities refer to a nominal \(5\%\) test.}\label{tab:map}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{32mm}>{\raggedright\arraybackslash}p{48mm}Y@{}}
\toprule
Result & Model or condition & Consequence\\
\midrule
Theorem~\ref{thm:common} & Common design law, convex ball, squared loss, SCAD & First-order variance shrinks. Rejection can tend to one with relative variance consistency.\\
Theorem~\ref{thm:logistic} & Ordinary logistic link, Gaussian or binary responses & The limiting size can be any value from \(5\%\) to one. Proposition~\ref{prop:binary} gives a binary sign test.\\
Theorem~\ref{thm:weighted} & Same design law across groups, convex ball, weighted loss, SCAD & First-order variance is \(4.06\). With a valid scale the limit is \(14.7527\%\).\\
Theorem~\ref{thm:repair} & Segment envelope, scalar Lindeberg condition, variance bounded below & Normal calibration holds. Corollary~\ref{cor:relative} gives relative conditions for shrinking variances.\\
Proposition~\ref{prop:splitSCAD} & Gaussian linear model, stratified halves, sample-size dependent SCAD penalty & Full-sample variance is 16. Rejection at a fixed interior null tends to \(10.76\%\) for unit-variance columns.\\
Appendix~\ref{sec:sign} & Linear link, weak identification & The probability of underestimating the target tends to \(81.8731\%\).\\
Appendix~\ref{sec:strong} & Well-conditioned design, disconnected sets, weak overlap & Three variances tend to nine. Rejection can tend to one. Appendix~\ref{sec:overlap} quantifies overlap.\\
Appendix~\ref{sec:fixed} & Fixed populations, near collinearity & The inconsistent variance estimate stays away from zero. Rejection is at least \(52.2972\%\) in the limit.\\
\bottomrule
\end{tabularx}
\end{table}

Let \(s_l=\|\theta_l\|_0\) and \(s=\max_l s_l\). \PH{} Condition~1 requires estimation errors of orders \(\Op(\sqrt{s_l\log p/n_l})\) and \(\Op(s_l\sqrt{\log p/n_l})\) in the Euclidean and \(\ell_1\) norms, respectively, and a mean-zero observation function \(L_l\) such that
\begin{equation}\label{eq:alin}
 \sqrt{n_l}(\htheta_l-\theta_l)=n_l^{-1/2}\sum_{i=1}^{n_l}L_{li}+\op(1).
\end{equation}
We use Euclidean norm for vector remainders. \PH{} Condition~2 bounds \(g_l,g'_l,g''_l\) at all indices from the compact parameter sets by an envelope of uniformly bounded sub-Weibull norm of order \(\tau_0\). It also requires uniformly sub-Gaussian errors and unit projections of the covariates. Condition~3 bounds the second moment of either true prediction under either law. \PH{} Theorem~1 further assumes
\[
 \sqrt n(\pi_0-\omega_0)=o(1),\qquad
 s^2(\log p)^{2\vee(4/3+2/\tau_0)}=o(n).
\]
These rates hold in Theorems~\ref{thm:common}--\ref{thm:weighted} and Proposition~\ref{prop:splitSCAD}.

\subsection{The normalization and the two tests}
Put \(G_l=F[\psi Xg'_l(X\T\theta_l)]\). In the balanced case the variance in \PH{} Theorem~1 is
\begin{equation}\label{eq:sig}
 \sd^2=\tfrac12\sum_{l=0}^1 P_l W_l^2,\qquad
 W_l=\psi^2-P_l\psi^2+4(-1)^l G_l\T L_l .
\end{equation}
We index the quantity denoted by \(\sigma_d\) in \PH{} by \(n\) to allow for changing dimension. \PH{} Theorem~1 and Corollary~1 assert standard normal limits for \(\sqrt n(\hd-d)\) divided by \(\sd\) and a consistent estimate \(\hs\), respectively. For half squared loss, \PH{} (17) uses the empirical Hessian \(\widehat I_l\) and residual scores on the selected coordinates, padded with zeros elsewhere. In our notation
\[
 \widehat L_{li}=\widehat I_l^{-1}X_{li}g_l'(X_{li}\T\htheta_l)\hat\varepsilon_{li},
 \qquad \widehat G_l=\sum_j\pi_j\mathbb P_j[\hpsi Xg'_l(X\T\htheta_l)] ,
\]
with coordinate restriction understood. The resulting estimate is
\begin{equation}\label{eq:17}
 \hs_{17}^2=\tfrac12\sum_l\widehat{\V}_l(\hpsi^2)
       +8\sum_l\mathbb P_l(\widehat G_l\T\widehat L_l)^2 .
\end{equation}
The within-group variance uses divisor \(m\). The cross term in \eqref{eq:sig} vanishes if \(\E(L_l\mid X)=0\). Consistency of empirical second moments requires a separate argument.

For \(a_n\to\infty\) and \(a_n=o(\sqrt n)\), \PH{} (11) switches between a boundary statistic and a proxy computed from two equal halves of each sample. Write the two half-sample estimates as \(\hd_1,\hd_2\). Then
\begin{equation}\label{eq:switch}
 \LL=\frac{\sqrt n(\hd-\Delta)}{\hs},\qquad
 \CC=\frac{\sqrt n(\hd_1-\hd_2)}{2\hs},\qquad
 \AAda=\LL\ind_{\{\LL>-a_n\}}+\CC\ind_{\{\LL\le-a_n\}} .
\end{equation}
Let \(\JJ\) be the statistic in \PH{} (12), which adds nonnegative model-checking terms to \(\AAda\). Whenever these statistics are defined, for every common critical value \(z>0\),
\[
 \{\LL>z\}\subseteq\{\AAda>z\}\subseteq\{\JJ>z\}.
\]
The inclusions hold sample by sample. At the boundary the switch retains \(\LL\) with probability tending to one if \(\LL\) is tight or tends to \(+\infty\) in probability.

\section{A common covariate law and a convex parameter space}\label{sec:common}

We construct two regressions under ordinary squared loss. The population distance measures the separation of the two functions. The first-order variance measures the sensitivity of that separation to perturbations in the fitted directions. We keep the former fixed and vary the latter through a single exponent.

\subsection{A common link and an unrestricted choice of support}

In Sections~\ref{sec:common} and~\ref{sec:logistic}, let \(s\) tend to infinity through even integers. In this section \(s\) counts active coordinates other than the leading signal. Each group has \(r=s+1\) nonzero coefficients. Take \(m=s^6\) and either \(p=5m\) or \(p=\lceil(2s+2)\log s\rceil\). Both give \(r/p\to0\) and the latter even gives \(p^5/m\to0\). Let \(D,R,H_1,H_2,\ldots\) be independent symmetric signs. Fix \(\gamma\ge2\), set \(\eta_1=0\) and \(\eta_j=j^{-\gamma}\) for \(j\ge2\), and define
\begin{equation}\label{eq:cx}
\begin{split}
 (U,V)&=\begin{cases}(2R,R),&D=1,\\(R,2R),&D=-1,\end{cases}\\
 W_j&=\ind_{\{D=1\}}(H_j+\eta_jR),\qquad
 X=2(U,V,W_1,\ldots,W_{p-2})\T .
\end{split}
\end{equation}
Both groups independently sample the first \(p\) coordinates of the same infinite sequence. Thus \(\dd P_1^X/\dd P_0^X=1\) on the common compact support in each dimension. The ratio is with respect to a common dominating measure. The regression coefficients and hence the full joint laws change with \(s\).

Let \(H(u)\) be zero on \(u\le0\), equal to \(3u^2-2u^3\) on \(0<u<1\) and one on \(u\ge1\). Both groups use the same strictly increasing odd link, defined by
\begin{equation}\label{eq:cg}
 g(0)=0,\qquad g'(t)=\frac43-\frac23 H(2|t|-5/2).
\end{equation}
Then \(g\in C^2\), \(2/3\le g'\le4/3\), \(|g''|\le2\) and \(g(2)-g(1)=1\). The link is affine on the intervals of radius \(1/4\) about \(\pm1\) and \(\pm2\), with slopes \(\rho=4/3\) and \(\rho/2\), respectively.

Set \(J_s=\{s+1,\ldots,2s\}\) and \(b=1/16\). Subscripts on unit vectors indicate coordinates. Take
\[
 \theta_0=\tfrac12 e_U+\tfrac{b}{2s}\sum_{j\in J_s}e_{W_j},
 \qquad
 \theta_1=\tfrac12 e_V+\tfrac{b}{4s}\sum_{j\in J_s}e_{W_j},
 \qquad Y_l=g(X\T\theta_l)+\varepsilon_l .
\]
The errors are independent standard Gaussians, independent of the design. Both groups solve the full penalized problem on the same compact convex ball \(\Theta=\{\theta\in\mathbb R^p:\|\theta\|_1\le1\}\), given by
\begin{equation}\label{eq:fullscad}
 \htheta_l\in\arg\min_{\theta\in\Theta}
 \left\{\tfrac12\mathbb P_l[Y_l-g(X\T\theta)]^2+
              \sum_{k=1}^p p_\lambda(|\theta_k|)\right\}.
\end{equation}
Both parameters are at least \(15/32\) from the boundary in \(\ell_1\) distance. Every coordinate can be positive, negative or zero. We use the smoothly clipped absolute deviation penalty (SCAD) \cite{fanli} with \(a=3.7\), \(p_\lambda(0)=0\) and derivative
\[
 p_\lambda'(t)=\lambda\ind_{\{0<t\le\lambda\}}+(a\lambda-t)_+\ind_{\{t>\lambda\}}/(a-1),\qquad t>0.
\]
The result holds simultaneously for every tuning value in \([\log m/\sqrt m,2\log m/\sqrt m]\) in each group. We specify this range for the construction. We make no assumption about where an empirical tuning procedure in \PH{} would place \(\lambda\).

On \(D=1\) the two indices are \(2R+x\) and \(R+x/2\), where \(x=(b/s)\sum_{j\in J_s}W_j\) satisfies \(|x|\le2b\). The perturbation adds \(\rho x/2\) to each prediction. On \(D=-1\) the two indices are \(R,2R\). Consequently, throughout the support,
\begin{equation}\label{eq:cpsi}
 \psi=DR,\qquad \psi^2=1,\qquad d=\Delta=1 .
\end{equation}
The design contribution to the first-order variance is zero. The score contribution is positive in every row.

\subsection{Three limiting rejection probabilities}

Let \(\eta=(\eta_j)_{j\in J_s}\), \(e=\eta\T\eta\), and \(\nu=e/(2+e)\). The sampling variance below is unconditional, including selection errors. We count undefined denominators as nonrejections. In this construction their probability tends to zero.

\begin{theorem}[Second-order bias under a common design law]\label{thm:common}
The model in \eqref{eq:cx}--\eqref{eq:fullscad} satisfies \PH{} Conditions~1--3 and the proportion and sparsity rates of \PH{} Theorem~1. The design covariance and population information matrices have eigenvalues uniformly bounded above and away from zero. With probability tending to one the global SCAD fits recover both unknown supports. Both active estimates have nondegenerate score expansions. The scalar first-order terms satisfy the standardized Lindeberg condition, with \(\sigma_n^2=16\nu>0\). For \(v_*^2=16\nu+24r/m\),
\begin{align}
 \frac{\sqrt{2m}(\hd-1-2r/m)}{v_*}&\Rightarrow\Ga(0,1),
 &\frac{\V\{\sqrt{2m}(\hd-1)\}}{v_*^2}&\longrightarrow1,\label{eq:cclt}\\
 \hs_{17}^2&=16\nu+48r/m+\op(\nu+r/m).\label{eq:c17}
\end{align}
For \(2\le\gamma<3\), \(v_*^2/\sigma_n^2\to1\) and \(\hs_{17}^2/\sigma_n^2\plimto1\). Using the first-order variance, the sampling variance or \PH{} (17), the limiting boundary rejection probability of \PH{} (11) at level \(5\%\) is
\begin{equation}\label{eq:transition}
 \begin{cases}
 0.05,& 2\le\gamma<5/2,\\
 \pbar(\zval-8/\sqrt{15})=0.663026609\ldots,&\gamma=5/2,\\
 1,&5/2<\gamma<3 .
 \end{cases}
\end{equation}
\end{theorem}

The text following \PH{} Theorem~1 requires \(\sigma_d^2>0\) and excludes zero. Under rowwise positivity, Theorem~\ref{thm:common} gives a counterexample. A requirement of \(\liminf\sigma_d^2>0\) excludes this construction. Section~\ref{sec:weighted} treats a constant variance for a general loss. Section~\ref{sec:repair} gives a positive result for regular scores and nonvanishing variance.

\subsection{Selection among all candidate variables}\label{sec:oracle}

We prove that for each fixed \(K>0\), outside an event of probability \(O(m^{-K})\), the unique global minimizer of \eqref{eq:fullscad} coincides with least squares on the true support in the affine part of the link. One event works for the entire tuning interval.

\paragraph{Moments and tails.}
Write \(\eta_{\rm all}=(\eta_j)_{1\le j\le p-2}\). For arbitrary \(x,y,z\),
\[
 \E(xU+yV+z\T W)^2
 =\tfrac12\{(2x+y+\eta_{\rm all}\T z)^2+(x+2y)^2+\|z\|_2^2\}.
\]
The matrix \(\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)\) has smallest singular value one and \(\|\eta_{\rm all}\|_2^2\le\sum_{j\ge2}j^{-4}<1/2\). Applying \((u+v)^2\ge u^2/2-v^2\) to the first square bounds the right side below by \((x^2+y^2+\|z\|_2^2)/4\). The factor two in \(X\) gives \(\lambda_{\min}(\E XX\T)\ge1\). Hence the minimum eigenvalue of \(I_l=\E[g'(X\T\theta_l)^2XX\T]\) is at least \(4/9>1/(a-1)\). The same identity gives uniform upper bounds. Conditionally on \(D\), every unit projection is a sum of independent signs with bounded sum of squared coefficients, so the projections are uniformly sub-Gaussian. On the entire ball \(|X\T\theta|\le4\), allowing a constant envelope. Both dimensions satisfy \(r^2(\log p)^{7/3}=o(m)\).

\paragraph{Localization of all global minimizers.}
Suppress the group index. Denote the true vector by \(\theta_*\) and set \(L=\sqrt{\log m/m}\). With probability at least \(1-O(m^{-K})\), the largest entrywise errors of both the raw empirical second moment and \(\mathbb P[g'(X\T\theta_*)^2XX\T]\) are \(O_K(L)\). On the same event,
\[
 \sup_{\theta\in\Theta}
 |\mathbb P\{\varepsilon[g(X\T\theta)-g(X\T\theta_*)]\}|=O_K(L).
\]
The matrix bounds follow by bounded-variable concentration and a union bound. For the last display condition on the design. The Gaussian process inside the supremum has increment standard deviations dominated by those of the corresponding linear process multiplied by \(4/3\). Sudakov--Fernique comparison \cite{gaussianbook}, applied to both signs, bounds the expected supremum by \(O(\sqrt{\log(p)/m})\) since the dual norm of \(\ell_1\) is the coordinate maximum. Gaussian concentration applies with Lipschitz constant \(O(1/\sqrt m)\) in the error vector.

Compare any global minimizer \(\theta\) with the truth. The bounds \(g'\ge2/3\) and \(\|\theta-\theta_*\|_1\le2\), together with the preceding event, give
\[
 \|\theta-\theta_*\|_2^2+\sum_k p_\lambda(|\theta_k|)
 \le C_K(L+r\lambda^2)=:E_m .
\]
Coordinates of magnitude at most \(\lambda\) have total magnitude at most \(E_m/\lambda\). At most \(E_m/\lambda^2\) coordinates exceed \(\lambda\) in magnitude. Combine the latter set with the true support and apply Cauchy--Schwarz to obtain
\[
 \|\theta-\theta_*\|_1\le E_m/\lambda+
   \sqrt{(r+E_m/\lambda^2)E_m}=o(1).
\]
Since \(\|X\|_\infty\le4\) and the true indices have slack at least \(1/8\), every global solution stays in the same affine pieces as the truth at every point of the support.

\paragraph{Global uniqueness and the score representation.}
Let \(S\) be the true support and \(A_i=g'(X_i\T\theta_*)X_i\). For comparison in the proof define
\[
 \tilde\theta_S=\theta_{*,S}+
 (\mathbb P A_S A_S\T)^{-1}\mathbb P A_S\varepsilon,\qquad
 \tilde\theta_{S^c}=0.
\]
The restricted Gram matrix is well conditioned on the preceding event. Conditional on the design, Gaussian tail bounds give \(O_K(L)\) for both the largest coordinate error and the largest inactive residual score, except with probability \(O(m^{-K})\). For the latter bound use the contraction of the orthogonal residual projection. Thus \(\tilde\theta\) is interior, all active magnitudes exceed \(a\lambda\) since \(s\lambda=o(1)\), and every inactive score has magnitude below \(\lambda/2\).

For any localized global solution put \(v=\theta-\tilde\theta\). By convexity of \(p_\lambda(|t|)+t^2/[2(a-1)]\), the difference in objectives between \(\theta\) and \(\tilde\theta\) is bounded below by
\begin{equation}\label{eq:global}
 \tfrac12\{4/9-1/(a-1)\}\|v\|_2^2+
 \tfrac\lambda2\|v_{S^c}\|_1-C_K L\|v\|_1^2.
\end{equation}
Now \(\|v\|_1^2\le2r\|v\|_2^2+4\|v_{S^c}\|_1\), \(rL=o(1)\) and \(L=o(\lambda)\), forcing \(v=0\). The linear penalty at zero supplies the inactive-coordinate term in \eqref{eq:global}. The optimization itself eliminates the inactive variables.

The rates of \PH{} Condition~1(i) follow. With \(I_{l,S}\) the active principal submatrix, the influence vector is \(L_{l,S}=I_{l,S}^{-1}A_S\varepsilon_l\) on the support and zero elsewhere. Replacing the empirical matrix by its population counterpart costs \(\Op(rL\sqrt r)=\op(1)\) in Euclidean norm after multiplication by \(\sqrt m\). The active Gaussian score covariance equals the information, so its variance in every deterministic unit direction on the support is bounded below.

\subsection{Why variance consistency does not remove the bias}\label{sec:expansion}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:common}]
In the two groups the active derivative vectors are \(\operatorname{diag}(2\rho,\rho,\ldots,\rho)Z\) and \(2\rho Z\), respectively, where \(Z=(R,W_{J_s}\T)\T\). Write
\[
 Q=\E ZZ\T=\begin{pmatrix}1&\eta\T/2\\ \eta/2&(I+\eta\eta\T)/2\end{pmatrix},
 \qquad q=\E Z\psi=\binom{0}{\eta/2}.
\]
Taking a Schur complement gives \(q\T Q^{-1}q=\nu\). The invertible diagonal changes of scale cancel from the prediction errors. Since \(\psi^2=1\), the scalar terms in \eqref{eq:sig} reduce to \(\pm4q\T Q^{-1}Z\varepsilon\). Thus \(\sigma_n^2=16\nu\). Their standardized fourth moments are uniformly bounded by sub-Gaussianity and \(\|Q^{-1}q\|_2=O(\sqrt\nu)\). This proves the Lindeberg assertion.

\paragraph{An exact conditional calculation.}
Let \(Q_l=\mathbb P_l ZZ\T\), \(q_l=\mathbb P_l Z\psi\), \(\bar Q=(Q_0+Q_1)/2\), \(\bar q=(q_0+q_1)/2\), \(u_l=Q_l^{-1}\mathbb P_l Z\varepsilon_l\) and \(u=u_0-u_1\). On the event identified in Section~\ref{sec:oracle}, \(\hpsi=\psi+Z\T u\), so
\begin{equation}\label{eq:decomposition}
 \hd-1=2\bar q\T u+u\T\bar Q u .
\end{equation}
To compute its law, first form the linear solutions on the fixed true supports without conditioning on the selection event. Given the designs, \(u\sim\Ga(0,V_m)\) with \(V_m=(Q_0^{-1}+Q_1^{-1})/m\). The conditional mean and variance of the right side are exactly
\begin{equation}\label{eq:trace}
 B_m=\operatorname{tr}(\bar Q V_m),\qquad
 C_m=4\bar q\T V_m\bar q+2\operatorname{tr}\{(\bar Q V_m)^2\}.
\end{equation}
For this calculation set the right side of \eqref{eq:decomposition} to zero if either empirical matrix has an eigenvalue outside fixed positive bounds enclosing the population spectra. The probability of this event or of failure of the oracle representation decays faster than any fixed inverse power of \(m\). The actual \(\hd\) is uniformly bounded. On the good design event the conditional fourth moment of the quadratic polynomial is bounded. Cauchy--Schwarz therefore transfers the second-moment calculation to the actual estimator at every polynomial precision needed below.

\paragraph{The second-order constants.}
For fixed \(k\ge1\), \(\|Q_l-Q\|_{\rm op}=O_{L^k}(\sqrt{r/m})\), where the norm is the operator norm and \(O_{L^k}\) bounds the \(k\)th mean norm. This follows by applying Bernstein's inequality to squared sub-Gaussian projections on a \(1/4\)-net of the unit sphere and integrating the tail. The inverse differences on the good event obey the same bound. Hence
\[
 B_m=2r/m+O_{L^2}\big((r/m)^{3/2}\big),\qquad
 4m\operatorname{tr}\{(\bar Q V_m)^2\}=16r/m+o_{L^1}(r/m).
\]
Set \(T_m=\nu+r/m\). Since \(\psi^2=1\), \(\Cov(\bar q-q)=(Q-qq\T)/(2m)\). We obtain
\begin{equation}\label{eq:q_conc}
 \bar q\T Q^{-1}\bar q=\nu+r/(2m)+o_{L^1}(T_m).
\end{equation}
Indeed the cross term has standard deviation \(O(\sqrt{\nu/m})\). The quadratic term in the centered sample mean has expectation \((r-\nu)/(2m)\). Expand the squared norm of the sum of the \(2m\) centered vectors whitened by \(Q^{-1/2}\). The diagonal terms and the inner products with distinct indices contribute \(O(r^2/m^3)\) and \(O(r/m^2)\), respectively, to the variance of the squared norm of the average. These bounds use only a fourth moment of order \(O(r^2)\) for each vector norm and a bounded covariance operator norm.

Replacing \(V_m\) by \(2Q^{-1}/m\) in \eqref{eq:trace} and using \(\|\bar q\|_2=O_{L^4}(\sqrt{T_m})\) gives \(2mC_m=16\nu+24r/m+o_{L^1}(T_m)\). The random empirical gradient contributes \(8r/m\) and the quadratic form contributes \(16r/m\). Since \(2m\E(B_m-2r/m)^2=o(T_m)\), the law of total variance proves the variance assertion in \eqref{eq:cclt}.

\paragraph{Centered limit.}
Condition on the design and diagonalize \(V_m^{1/2}\bar Q V_m^{1/2}\). After centering and dividing by its conditional standard deviation the polynomial becomes
\(\sum_{i=1}^r[a_i(\xi_i^2-1)+b_i\xi_i]\), where the \(\xi_i\) are independent standard normals and \(2\sum_i a_i^2+\sum_i b_i^2=1\). The spectral bounds imply \(\max_i|a_i|=O(1/\sqrt r)\), even if the linear term concentrates in one direction. The log characteristic function of one summand is
\[
 -\mathrm i t a_i-\tfrac12\log(1-2\mathrm i t a_i)
 -\frac{t^2 b_i^2}{2(1-2\mathrm i t a_i)} .
\]
For fixed \(t\), expansion and summation give \(-t^2/2+O_t(\max_i|a_i|)\). The conditional normal limit and the preceding bounds on the conditional mean and variance prove \eqref{eq:cclt}.

\paragraph{The variance estimator in \PH{} (17).}
Let \(h=\bar q+\bar Q u\). The diagonal factors cancel again. In \(Z\) coordinates each empirical sandwich matrix is \(Q^{-1}+\op(1)\) in operator norm. In fact \(\mathbb P_l ZZ\T\varepsilon_l^2-Q\) has Frobenius norm \(\Op(r/\sqrt m)\) and \(\max_i|Z_i\T u_l|=\Op(r/\sqrt m)=\op(1)\). The latter bound controls the squared prediction errors when replacing errors by residuals. Cauchy--Schwarz controls the mixed terms. Conditional Gaussian moments and \eqref{eq:q_conc} give
\[
 h\T Q^{-1}h=\nu+\frac{r}{2m}+\frac{2r}{m}+\op(T_m).
\]
The cross term has conditional standard deviation \(\Op(\sqrt{T_m/m})\), and the last quadratic term has standard deviation \(O(\sqrt r/m)\) on the good designs. Together the score terms contribute \(16\nu+40r/m+\op(T_m)\). Also \(\hpsi^2=1+2\psi Z\T u+(Z\T u)^2\). Its average within-group variance is \(4u\T\bar Q u+\op(r/m)=8r/m+\op(r/m)\), using \((q_l\T u)^2=\Op(T_m/m)\) and the vanishing maximal prediction error. Summing the contributions proves \eqref{eq:c17}.

\paragraph{The transition.}
Let \(C_\gamma=\int_1^2x^{-2\gamma}\dd x\). A Riemann sum gives \(\nu\sim C_\gamma s^{1-2\gamma}/2\). When \(\gamma<3\), \(r/(m\nu)\to0\), so both variance ratios tend to one. In units of the first-order standard deviation the uncorrected shift is
\begin{equation}\label{eq:cmean}
 \frac{\sqrt{2m}\,2r/m}{4\sqrt\nu}
 =\frac r{\sqrt{2m\nu}}\sim\frac{s^{\gamma-5/2}}{\sqrt{C_\gamma}}.
\end{equation}
At \(\gamma=5/2\), \(C_\gamma=15/64\). Slutsky's lemma covers a bounded shift. For a divergent shift, use tightness of the centered statistic and relative consistency of the scale. The adaptive rule retains the boundary statistic with probability tending to one in each case, proving \eqref{eq:transition}.
\end{proof}

\paragraph{Fluctuations at the scale of the trace terms.}
In the i.i.d.\ design at $\gamma=5/2$, the expansion \eqref{eq:c17} has remainder
$\op(\nu+r/m)$. The distinction between this remainder and $\op(r/m)$
matters. In the notation of \eqref{eq:trace}, for independent standard
normals $Z_X,Z_\varepsilon$ we have the joint limit
\[
\begin{pmatrix}
 \sqrt{2m}(\hd-1-2r/m)/(4\sqrt\nu)\\
 (m/r)(2m C_m-16\nu)\\
 (m/r)(\hs_{17}^2-16\nu)
\end{pmatrix}
\ \Rightarrow\
\begin{pmatrix}
 Z_\varepsilon\\
 24+\sqrt{60}\,Z_X\\
 48+\sqrt{60}\,Z_X+\sqrt{240}\,Z_\varepsilon
\end{pmatrix}.
\]
Here $C_m$ is the conditional variance of the oracle polynomial,
before integrating over the designs. The last component has variance
$300$ although $\hs_{17}^2/(16\nu)\plimto1$.

To prove this, set $A_m=\bar q-q$. The Riemann sum
$\sum_{j=s+1}^{2s}j^{-5}\sim (15/64)s^{-4}$ gives $m\nu/r^2\to15/128$.
The estimates used for \eqref{eq:q_conc} give
$A_m\T Q^{-1}A_m=r/(2m)+\op(r/m)$. Conditional Gaussian moments give
$u\T Q u=2r/m+\op(r/m)$ and $A_m\T u=\Op(\sqrt r/m)$.
The empirical sandwich matrices in the transformed basis differ from
$Q^{-1}$ by $\Op(r/\sqrt m)$ in operator norm by the Frobenius and
maximal fitted error bounds above. Their contribution to the replacement
error is $\Op((\nu+r/m)r/\sqrt m)=\op(r/m)$. Likewise
$(\bar Q-Q)u=\Op(r/m)$ in Euclidean norm, negligible in the squared
norm of $h$ since $\|h\|_2=\op(1)$. In particular the cross term $q\T u$ must be retained at this
scale. Using the within-group contribution
$8r/m+\op(r/m)$ yields
\[
 \hs_{17}^2=16\nu+48r/m+
 32\{q\T Q^{-1}A_m+q\T u\}+\op(r/m).
\]
Replacing $V_m$ by $2Q^{-1}/m$ in $2m C_m$ costs
$\Op((\nu+r/m)\sqrt{r/m})=\op(r/m)$, so
\[
 2m C_m=16\nu+24r/m+32q\T Q^{-1}A_m+\op(r/m).
\]
The design term $q\T Q^{-1}A_m$ has variance
$(\nu-\nu^2)/(2m)$ and satisfies a central limit theorem by the
uniform fourth moment bound for normalized projections and $\psi^2=1$.
Given the designs, $q\T u$ is centered normal with variance
$(2\nu/m)(1+\op(1))$ on the good design event. Conditional characteristic
functions give independent limits after normalization. Finally,
\eqref{eq:decomposition} gives
$\hd-1-2r/m=2q\T u+\op(\sqrt{\nu/m})$ since both the centered quadratic
fluctuation and $A_m\T u$ are $\Op(\sqrt r/m)$. This proves the joint
limit since $32^2(15/128)/2=60$ and $32^2(15/128)\cdot2=240$. It concerns the finer scale of the trace terms and leaves the
first-order variance ratios and rejection limits unchanged.

\paragraph{The joint test of \PH{} Theorem~3.}
One can append a further independent covariate, uniform on \([-1,1]\) and multiplied by two, with true coefficient zero and available for selection. This changes none of the lower bounds or limits. Use this coordinate as the projection in \PH{} (13), with a rectangular kernel and bandwidth \(b_m=m^{-1/2}\). The argument in Step~5 of Appendix~\ref{sec:strong} applies. Specifically the adjacency matrix \(H\) satisfies \(\|H\|_{\rm op}=\Op(mb_m)\) and \(\tr(H^2)\asymp_p m^2 b_m\), where \(\asymp_p\) means that both ratios are bounded in probability. The residual perturbation has norm \(\Op(\sqrt r)\) and lies in a design-measurable \(r\)-dimensional space. The conditional second moment of the norm of the projection of \(H\varepsilon\) onto that space is at most \(r\|H\|_{\rm op}^2\). Replacing errors by residuals thus changes the numerator by \(\Op(rmb_m)=\op(m\sqrt{b_m})\). For the denominator use \(\max_i|Z_i\T u_l|=\Op(r/\sqrt m)\) and a Gaussian maximum bound. The Fisher statistic tends to \(\chi_2^2\) under the null. A diverging threshold for that term preserves \eqref{eq:transition}.

\section{The ordinary logistic link}\label{sec:logistic}

The affine pieces in Section~\ref{sec:common} made the quadratic term exact. We next use the standard logistic inverse link \(g(z)=(1+\exp(-z))^{-1}\) throughout. The same design and coefficients work for two response laws. In the first model, \(Y=g(X\T\theta)+\varepsilon\) with independent standard normal error and half squared loss. In the second, \(Y\mid X\) is Bernoulli with this success probability and we minimize the usual negative log likelihood \(\log(1+\exp z)-Yz\). For Bernoulli data \eqref{eq:17} uses the likelihood score \(X(Y-g(z))\) and Hessian \(XX\T g'(z)\) on the selected support. The variance formula is otherwise unchanged.

\subsection{Placing two logistic regressions exactly at the tolerance}

Write \(\phi=(1+\sqrt5)/2\), \(\beta=\operatorname{arcosh}(\phi)\) and
\[
 \delta=g(2\beta)-g(\beta),\quad \Delta=\delta^2=0.0225424859\ldots,\quad
 A=g'(2\beta),\quad B=g'(\beta).
\]
The choice of \(\beta\) gives \(2A=B\). This identity will cancel both leading gradient coordinates. Define
\begin{equation}\label{eq:logc}
 C_0=A^2+\delta g''(2\beta)<0,\qquad
 C_1=B^2-\delta g''(\beta)>0,\qquad k_*=\sqrt{-C_0/C_1}.
\end{equation}
Indeed \(\delta g''(2\beta)/A^2=-2/\phi\) and \(\delta g''(\beta)/B^2=-1/\phi^2\). Thus \(k_*=0.2066521\ldots\). The opposite signs permit exact cancellation of the population change in squared distance.

Use \(m=s^6\), either dimension in Section~\ref{sec:common}, and the signs \(D,R,H_j\) and variables \(U,V\) of \eqref{eq:cx}. Here \(W_j=\ind_{\{D=1\}}H_j\), with blocks \(J_0=\{1,\ldots,s\}\), \(J_1=\{s+1,\ldots,2s\}\). Write \(\bar W_l=s^{-1}\sum_{j\in J_l}W_j\). Let \(\chi\in\{0,1\}\) distinguish two designs. Both groups observe exactly the same covariate law,
\begin{equation}\label{eq:logdesign}
 X=16(U-\chi\bar W_0,V-\chi\bar W_1,W_1,\ldots,W_{p-2})\T .
\end{equation}
Our primary choice is \(\chi=0\). Then all the \(W_j\) are exchangeable and the covariates are initial segments of a fixed infinite sequence. The design law contains no information distinguishing the active \(W_j\) from the inactive ones. The alternative \(\chi=1\) makes selection easier to check in finite samples. Both versions permit scaling each covariate to unit variance before fitting, as proved in Appendix~\ref{sec:logselection}.

Use the entire ball \(\|\theta\|_1\le1/4\) in each SCAD fit, with the tuning interval of Section~\ref{sec:common}. For \(t=\xi s^\eta/\sqrt m\), fixed \(\xi>0\) and \(0<\eta<1\) (also \(\eta=0\) when \(\chi=1\)), set
\begin{align}
 16\theta_0&=\beta e_U+(\chi\beta/s+t)\sum_{j\in J_0} e_{W_j},\nonumber\\
 16\theta_1&=\beta e_V+(\chi\beta/s+k_s t)\sum_{j\in J_1} e_{W_j}.\label{eq:logtheta}
\end{align}
The labels \(U,V\) here refer to the first two coordinates of \eqref{eq:logdesign}. The indices reduce to \(\beta U+t\sum_{J_0} W_j\) and \(\beta V+k_s t\sum_{J_1}W_j\). Both parameters have a fixed margin to the boundary of the ball. With \(\chi=0\) the smallest active magnitude is \(k_st/16\) for large \(s\). Its ratio to the largest SCAD plateau threshold grows as \(s^\eta/\log m\) since \(k_s\to k_*>0\). With \(\chi=1\) the smallest magnitude is at least \(\beta/(16s)\). Neither support is imposed by the optimization.

To define \(k_s\), let \(S_0,S_1\) be independent sums of \(s\) symmetric signs. On \(D=1\), multiplication of the contrast by \(R\) gives the law of \(g(2\beta+tS_0)-g(\beta+ktS_1)\). On \(D=-1\), \(R\psi=-\delta\). Denote the resulting distance by \(d(k)\). Taylor expansion, symmetry and \(\E S_l^4=3s^2-2s\) give
\begin{equation}\label{eq:logroot}
 d(k)-\Delta=\tfrac12st^2(C_0+C_1 k^2)+O(s^2t^4)
\end{equation}
uniformly for \(k\in[k_*/2,2k_*]\), also after differentiating once in \(k\). For the derivative, expand the smooth integrand's first derivative in the second index through degree two, multiply by \(tS_1\), and use the fourth moments for the remainder. There is a unique root \(k_s=k_*+O(st^2)\) in this interval for all sufficiently large \(s\). Theorem~\ref{thm:logistic} and its boundary calculations use this exact root. The tolerance stays fixed along the sequence. Appendix~\ref{sec:density} gives the same limits with a smooth, strictly positive common density on the interior of a cube.

\subsection{The logistic limit and a correction}

Let \(j_l\) denote the information weight at the unperturbed index on \(D=1\), so that \((j_0,j_1)=(A^2,B^2)\) for Gaussian responses and \((A,B)\) for Bernoulli responses. Set
\begin{align}
 \mathcal B&=C_0/j_0+C_1/j_1,\qquad
 \mathcal K=\delta^2(A^2/j_0+B^2/j_1)+(C_0/j_0)^2+(C_1/j_1)^2,\nonumber\\
 \mathcal V&=2\delta^2(A^2+k_*^2B^2)+4(C_0^2/j_0+k_*^2 C_1^2/j_1).\label{eq:logconst}
\end{align}
Here \(\mathcal B>0\) for both laws. The quadratic terms contribute \(4\mathcal K s/m\) to the sampling variance and \(8\mathcal K s/m\) to the plug-in expression. The remainders in the theorem are relative to the combined scale. When the linear variance dominates, we do not claim an \(\op(s/m)\) remainder in the plug-in variance.

\begin{theorem}[Logistic regression with support recovery]\label{thm:logistic}
Under \eqref{eq:logdesign}--\eqref{eq:logtheta} both models satisfy \PH{} Conditions~1--3 and both additional rates. The design and information spectra are uniformly bounded above and away from zero. With probability tending to one both global SCAD solutions are unique and select exactly their true supports. The first-order variance satisfies \(\sigma_n^2\sim\mathcal V st^2>0\), with uniformly bounded standardized fourth moments of the scalar influences. Write \(v_\dagger^2=\sigma_n^2+4\mathcal K s/m\). Then
\begin{align}
 \frac{\sqrt{2m}(\hd-\Delta-\mathcal B s/m)}{v_\dagger}
 &\Rightarrow\Ga(0,1),\qquad
 \frac{\V\{\sqrt{2m}(\hd-\Delta)\}}{v_\dagger^2}\longrightarrow1,\label{eq:logclt}\\
 \hs_{17}^2&=\sigma_n^2+8\mathcal K s/m+\op(v_\dagger^2).\label{eq:log17}
\end{align}
For \(0<\eta<1\), both the sampling variance and \(\hs_{17}^2\) are relatively consistent for \(\sigma_n^2\). For any of these three scales the limiting boundary rejection probability of \PH{} (11) is
\begin{equation}\label{eq:logrej}
 \begin{cases}
 1,&0<\eta<1/2,\\
 \pbar(z_{1-\alpha}-\sqrt2\,\mathcal B/(\xi\sqrt{\mathcal V})), &\eta=1/2,\\
 \alpha,&1/2<\eta<1 .
 \end{cases}
\end{equation}
\end{theorem}

Thus one can obtain any limiting rejection probability strictly between \(\alpha\) and one by varying \(\xi\) at \(\eta=1/2\). In both models, with \(\hat s=(|\widehat S_0|+|\widehat S_1|)/2-1\), a boundary correction valid even at \(\eta=0\) for \(\chi=1\) is
\begin{equation}\label{eq:logfix}
 T_\dagger=\frac{\sqrt{2m}(\hd-\Delta-\mathcal B\hat s/m)}
 {\sqrt{\max\{\hs_{17}^2-4\mathcal K\hat s/m,\ 4\mathcal K\hat s/m\}}}
 \ \Rightarrow\ \Ga(0,1).
\end{equation}
Use nonrejection for an undefined fit or denominator. These constants apply to the stated family. Appendix~\ref{sec:logproof} gives a version using empirical derivatives and covariance matrices.

\begin{table}[htbp]
\centering\small
\caption{Logistic constants and limiting rejection at \(\alpha=0.05,\ \eta=1/2\). The last three columns follow from \eqref{eq:logrej}. These are limits, with no finite-sample support recovery assumed.}\label{tab:logconst}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Law & \(\mathcal B\) & \(\mathcal V\) & \(4\mathcal K\) & \(\xi=4\) & \(\xi=8\) & \(\xi=16\)\\
\midrule
Gaussian & 1.145898 & 0.014413 & 8.042572 & 95.82\% & 51.69\% & 21.15\%\\
Bernoulli & 0.241390 & 0.002948 & 0.306504 & 47.09\% & 19.52\% & 10.53\%\\
\bottomrule
\end{tabular*}
\end{table}

Figure~\ref{fig:log} shows how a change in the coefficient amplitude affects the size at the critical exponent. The limit depends on the ratio of the bias to the first-order standard error. A smaller amplitude reduces this standard error while leaving the leading bias unchanged.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[
 width=.975\linewidth,height=5.9cm,xmin=0,xmax=32,ymin=0,ymax=103,
 axis lines=left,axis line style={line},tick style={line},tick align=outside,
 ymajorgrids,grid style={line!50},xtick={0,4,8,12,16,20,24,28,32},
 ytick={0,20,40,60,80,100},
 xlabel={Coefficient amplitude \(\xi\)},ylabel={Rejection probability (\%)},
 label style={font=\small\sffamily,color=ink},
 tick label style={font=\footnotesize\sffamily,color=muted},
 every axis plot/.append style={line cap=round,line join=round},
 legend style={draw=none,fill=none,font=\footnotesize\sffamily,at={(.98,.96)},anchor=north east,cells={anchor=west},row sep=1pt}]
\addplot[teal,very thick] coordinates {
(1,100.00000) (1.2,100.00000) (1.4,100.00000) (1.6,100.00000) (1.8,100.00000) (2,99.99998)
(2.2,99.99965) (2.4,99.99655) (2.6,99.98050) (2.8,99.92533) (3,99.78453) (3.2,99.49641)
(3.4,98.99701) (3.6,98.23399) (3.8,97.17607) (4,95.81594) (4.2,94.16786) (4.4,92.26227)
(4.6,90.13973) (4.8,87.84528) (5,85.42420) (5.2,82.91899) (5.4,80.36766) (5.6,77.80288)
(5.8,75.25182) (6,72.73637) (6.2,70.27366) (6.4,67.87664) (6.6,65.55469) (6.8,63.31422)
(7,61.15923) (7.2,59.09180) (7.4,57.11245) (7.6,55.22055) (7.8,53.41454) (8,51.69224)
(8.2,50.05097) (8.4,48.48774) (8.6,46.99934) (8.8,45.58246) (9,44.23376) (9.2,42.94991)
(9.4,41.72761) (9.6,40.56369) (9.8,39.45504) (10,38.39870) (10.5,35.96840) (11,33.80695)
(11.5,31.87881) (12,30.15327) (12.5,28.60398) (13,27.20832) (13.5,25.94697) (14,24.80335)
(14.5,23.76328) (15,22.81454) (15.5,21.94663) (16,21.15047) (16.5,20.41819) (17,19.74299)
(17.5,19.11889) (18,18.54071) (18.5,18.00388) (19,17.50442) (19.5,17.03877) (20,16.60383)
(20.5,16.19682) (21,15.81528) (21.5,15.45703) (22,15.12011) (22.5,14.80276) (23,14.50341)
(23.5,14.22064) (24,13.95318) (24.5,13.69986) (25,13.45966) (25.5,13.23161) (26,13.01486)
(26.5,12.80861) (27,12.61217) (27.5,12.42486) (28,12.24609) (28.5,12.07532) (29,11.91203)
(29.5,11.75576) (30,11.60609) (30.5,11.46261) (31,11.32497) (31.5,11.19283) (32,11.06587)
};
\addlegendentry{Gaussian responses}
\addplot[ochre,very thick,dashed] coordinates {
(1,99.99983) (1.2,99.98376) (1.4,99.77872) (1.6,98.88362) (1.8,96.77078) (2,93.30407)
(2.2,88.74423) (2.4,83.51901) (2.6,78.03459) (2.8,72.59576) (3,67.39812) (3.2,62.54956)
(3.4,58.09679) (3.6,54.04770) (3.8,50.38757) (4,47.08977) (4.2,44.12255) (4.4,41.45297)
(4.6,39.04923) (4.8,36.88175) (5,34.92369) (5.2,33.15106) (5.4,31.54262) (5.6,30.07967)
(5.8,28.74581) (6,27.52670) (6.2,26.40977) (6.4,25.38403) (6.6,24.43986) (6.8,23.56881)
(7,22.76346) (7.2,22.01730) (7.4,21.32456) (7.6,20.68016) (7.8,20.07959) (8,19.51886)
(8.2,18.99441) (8.4,18.50307) (8.6,18.04201) (8.8,17.60870) (9,17.20085) (9.2,16.81643)
(9.4,16.45358) (9.6,16.11066) (9.8,15.78614) (10,15.47867) (10.5,14.77673) (11,14.15738)
(11.5,13.60746) (12,13.11637) (12.5,12.67551) (13,12.27782) (13.5,11.91746) (14,11.58958)
(14.5,11.29012) (15,11.01565) (15.5,10.76325) (16,10.53043) (16.5,10.31506) (17,10.11531)
(17.5,9.92956) (18,9.75643) (18.5,9.59471) (19,9.44332) (19.5,9.30134) (20,9.16792)
(20.5,9.04233) (21,8.92391) (21.5,8.81208) (22,8.70631) (22.5,8.60613) (23,8.51111)
(23.5,8.42088) (24,8.33508) (24.5,8.25340) (25,8.17556) (25.5,8.10129) (26,8.03036)
(26.5,7.96256) (27,7.89767) (27.5,7.83552) (28,7.77594) (28.5,7.71879) (29,7.66390)
(29.5,7.61116) (30,7.56044) (30.5,7.51163) (31,7.46462) (31.5,7.41932) (32,7.37563)
};
\addlegendentry{Bernoulli responses}
\addplot[ink,densely dotted,thick] coordinates {(0,5) (32,5)};
\addlegendentry{Corrected limit}
\draw[line,thin] (axis cs:8,0) -- (axis cs:8,51.69224);
\addplot[only marks,mark=*,mark size=2.3pt,teal,forget plot] coordinates {(8,51.69224)};
\addplot[only marks,mark=square*,mark size=2.1pt,ochre,forget plot] coordinates {(8,19.51886)};
\node[teal,anchor=south west,font=\footnotesize\sffamily] at (axis cs:8.3,51.8) {51.69\%};
\node[ochre,anchor=south west,font=\footnotesize\sffamily] at (axis cs:8.3,19.6) {19.52\%};
\end{axis}
\end{tikzpicture}
\caption{Limiting size of the adaptive test at \(\eta=1/2\) as given by \eqref{eq:logrej}. The marked points correspond to \(\xi=8\). The correction in \eqref{eq:logfix} has limiting size \(5\%\) for both response laws.}\label{fig:log}
\end{figure}

\subsection{A finite-sample sign test for binary responses}\label{sec:binary}

For binary responses, a different calibration can protect the entire similarity null. Let \(\mu_l(X)=\E(Y_l\mid X)\) and \(d=F(\mu_0-\mu_1)^2\), with a common covariate law \(F\). Fix any measurable \(f(X)\in\{-1,1\}\) in advance or learn it on data independent of both evaluation samples. Put \(Z_l=1/2+f(X)(Y_l-1/2)\). With \(n=2m,\ 0<\Delta<1\), define
\[
 N_f=\sum_{i=1}^m Z_{0i}+\sum_{i=1}^m(1-Z_{1i}),\qquad
 p_\Delta=(1+\sqrt\Delta)/2 .
\]
Let \(k\) be the smallest integer at least \(np_\Delta\) with \(\Prob\{\bi(n,p_\Delta)>k\}\le\alpha\).

\begin{prop}[A binomial bound for the composite null]\label{prop:binary}
The rule \(N_f>k\) has finite-sample size at most \(\alpha\) over \(d\le\Delta\). For \(\alpha<1/2\), if \(d=\Delta+h/\sqrt n\), \(\|\mu_0-\mu_1-\sqrt\Delta f\|_{F,2}^2=o(n^{-1/2})\) and \(\E Z_0+\E Z_1\to1\) for the fixed direction, the limiting rejection probability is
\begin{equation}\label{eq:binpower}
 \pbar\left(z_{1-\alpha}-\frac{h}{2\sqrt\Delta\sqrt{1-\Delta}}\right).
\end{equation}
For the logistic arrays above the observable sign \(f=DR\) meets the two conditions at \(h=0\).
\end{prop}

\begin{proof}
Condition on any independent training data. The summands are independent Bernoulli variables. Their average success probability is
\[
 \bar p=\{1+F[f(\mu_0-\mu_1)]\}/2\le (1+\sqrt d)/2 .
\]
For integer \(k\ge n\bar p\), Hoeffding's comparison \cite{hoeffding} bounds the upper tail by that of \(\bi(n,\bar p)\). Under the null, binomial monotonicity then gives the claim. For the local statement expand the squared error in the hypothesis to obtain
\(\bar p=p_\Delta+h/(4\sqrt{n\Delta})+o(n^{-1/2})\).
The two types of summands both have success probabilities tending to \(p_\Delta\), so the ordinary triangular-array central limit theorem and convergence of the binomial quantile give \eqref{eq:binpower}. In \eqref{eq:logdesign} the sign of \(U-V\) is observable directly when \(\chi=0\), and by adding back the two block means when \(\chi=1\). It equals \(DR\). The squared error is \(O(st^2)=o(n^{-1/2})\) for \(\eta<1\), and the two limiting transformed means sum to one.
\end{proof}

In the submodel \(\mu_0=(1+f\sqrt d)/2,\ \mu_1=(1-f\sqrt d)/2\), \(N_f\) is exactly binomial with parameter \((1+\sqrt d)/2\). The rule attains the asymptotic likelihood-ratio bound there. At \(h=0.5\) and the logistic tolerance above, \eqref{eq:binpower} gives \(51.57\%\) power. If the chosen sign differs from the correct sign on a fixed positive fraction of this population, the mean contrast is multiplied by one minus twice that fraction. Local power then tends to zero. The direction must be chosen independently of the evaluation outcomes.

\paragraph{Learning the sign without knowing the support.}
Allow an arbitrary common permutation of the coordinates in \eqref{eq:logdesign}. On the scale in \eqref{eq:logdesign}, for the raw signs (\(\chi=0\)), the sign of the largest absolute coordinate is \(R\), and \(D=1\) exactly when more than two entries are nonzero. Thus no training is needed in that case. The following rule works for both designs on that scale. Reserve \(q=\lceil\log_2 m\rceil\) observations per group and use only their covariates. Find the pilot row with the smallest third-largest absolute coordinate. Denote the two largest coordinates in absolute value in that row by \(i,j\), breaking ties by input order. Define
\[
 f_{\rm pil}(x)=\operatorname{sgn}(x_i+x_j)
 \left(2\ind_{\{\max_{k\ne i,j}|x_k|>|x_i+x_j|/6\}}-1\right),
 \qquad \operatorname{sgn}(0)=1 .
\]
Use Proposition~\ref{prop:binary} on the remaining \(2(m-q)\) observations. The finite-sample level bound holds for every common design law, irrespective of the success of the pilot.

In the discrete design, any row with \(D=-1\) has exactly the two leading coordinates nonzero. Every \(D=1\) row has at least three nonzero coordinates for \(s\ge2\). Thus the pilot recovers the pair except with probability at most \(2^{-2q}\le m^{-2}\). On recovery, \((x_i+x_j)/16\) has sign \(R\) and absolute value between one and five. The remaining maximum divided by 16 equals \(\ind_{\{D=1\}}\). Thus \(f_{\rm pil}=DR\) on the entire support. On the same evaluation data, the rejection probabilities of this rule and the fixed direction differ by at most \(m^{-2}\). This bound also holds for the finite Walsh designs below. Since \(q=o(m)\), the limit in \eqref{eq:binpower} is unaffected on the aligned paths. In particular the method does not need the labels of the two nuisance blocks.

A second choice uses the outcomes of an independent pilot of size \(q=\lceil\log^2(\ee p)\rceil\) per group. Take \(i,j\) maximizing and minimizing the group difference in averages of \(X_k(Y-1/2)\) and use \(\operatorname{sgn}(x_i-x_j)\). After division by 16 the population differences are \(\delta/2,-\delta/2\) on the leading pair and zero elsewhere, up to \(O(\sqrt s\,t)\) uniformly by Cauchy--Schwarz. Boundedness and a union bound give correct ranking with probability tending to one. On recovery the conditional mismatch probability is \(O(\exp(-c s))\) for some \(c>0\), by concentration of the two block means. This is \(o(n^{-1/2})\), so the sign approximation required in Proposition~\ref{prop:binary} holds at the logistic boundary. The same argument applies to the smooth design in Appendix~\ref{sec:density}. Preselect one pilot rule before evaluating either test.

\subsection{Direct Bernoulli fits}\label{sec:binfits}

We simulated the full likelihood with \(\chi=1\), \(p=2s+2\), random covariate counts and binomial successes conditional on each cell. With \(\chi=0\) and \(\eta=1/4\) the smallest signal can remain below the SCAD threshold for very large \(s\). These finite experiments address \(\chi=1\) and omit the extra inactive columns used to ensure \(s/p\to0\) in the theorem. After flipping the binary response when \(R=-1\), the signed design has one cell on \(D=-1\) and sign rows on \(D=1\). At \(s=6\) the latter rows enumerate all \(2^{12}\) independent sign patterns and \(m=2^{30}\). The two larger experiments use two separate finite laws with \(m=s^6\). On \(D=1\) we sample a uniform row of the last \(2s\) columns of a Sylvester Hadamard matrix of order \(4s\). These Walsh signs have the same first two moments as the independent signs. We do not use these finite laws to prove the independent-sign limit. For each law we solve its own exact population boundary equation with \(t=s^{1/4}/\sqrt m\). In the two large cases \(m=2^{36},2^{42}\). Cell counts make these sizes computationally accessible.

We screen all coordinates using least squares on empirical cell logits with population cell weights and threshold \(2\lambda\) in absolute value, then solve the active likelihood scores. Both full fits and all four half-sample fits use \(\lambda=2\log N/\sqrt N\) for their actual group size \(N\). We check the global minimum on each trial as described in Appendix~\ref{sec:certificate}. No trial was discarded. Table~\ref{tab:binary} reports a separate evaluation after an exploratory run with the same row sizes. The normal and quadratic corrections use the boundary statistic. The sign rule was evaluated subsequently on the same draws. Its direction is the fixed function of the design given above.

\begin{table}[htbp]
\centering\small
\caption{Bernoulli null rejections, in percent. The nominal level is \(5\%\). All designs are random and common to both samples. The reference column uses the specified pair of regressions.}\label{tab:binary}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Law, \(s\) & Trials & \PH{} (11) & Center only & \eqref{eq:logfix} & Reference & Sign rule\\
\midrule
Independent, 6 & 2,000 & 8.60 & 0.25 & 0.40 & 4.90 & 5.35\\
Walsh, 64 & 10,000 & 100.00 & 0.75 & 2.26 & 4.34 & 5.14\\
Walsh, 128 & 10,000 & 100.00 & 0.76 & 3.26 & 4.96 & 4.96\\
\bottomrule
\end{tabular*}
\tabnote{Center only subtracts \(\mathcal B\hat s/m\) with the unmodified \PH{} (17) denominator. The \eqref{eq:logfix} column uses both leading constants. None of these experiments switched to the proxy. The sign rule uses Proposition~\ref{prop:binary}.}
\end{table}

The exploratory rejection rates for \PH{} (11) were \(9.35\%,99.98\%,100\%\). The 132,000 individual fits in the independent evaluation all passed the numerical checks. At \(s=6\) the marginal \(95\%\) interval for \PH{} (11) is \([7.41\%,9.92\%]\). With 10,000 rejections out of 10,000 the lower endpoint is \(99.9631\%\). The sign test has corresponding intervals \([4.40\%,6.43\%]\), \([4.72\%,5.59\%]\) and \([4.54\%,5.40\%]\). The two-moment normal correction is conservative at these sizes. The reference uses the \(95\)th percentile of the Gaussian quadratic polynomial in \eqref{eq:quadpoly}, from 100,000 independent draws per law using the known population matrices. This is a check at a specified boundary pair. Proposition~\ref{prop:binary} gives the composite-null guarantee.

\section{Gaussian calibration and two numerical experiments}\label{sec:calibrate}

\subsection{Correcting the center and the variance}

Let \(\hat r=(|\widehat S_0|+|\widehat S_1|)/2\) and form
\begin{equation}\label{eq:cfix}
 T_*=\frac{\sqrt{2m}(\hd-\Delta-2\hat r/m)}
 {\{\max(\hs_{17}^2-24\hat r/m,\,8\hat r/m)\}^{1/2}}.
\end{equation}
Do not reject on a failed fit or a zero denominator. At the specified boundary of Theorem~\ref{thm:common}, \(T_*\Rightarrow\Ga(0,1)\) even for \(\gamma\ge3\). Indeed \(\hat r=r\) with probability tending to one, and the lower truncation is asymptotically inactive. The constants use equal group sizes, matching effective designs and known unit error variance. For other designs the traces in \eqref{eq:trace} must be recalculated.

\begin{prop}[Power along an informative local path]\label{prop:power_common}
In Theorem~\ref{thm:common} take \(2\le\gamma<3\). In the active coordinates transformed by the two diagonal matrices of Section~\ref{sec:expansion}, shift the two true parameters by \(+\tau/2\) and \(-\tau/2\), respectively, where \(\tau=c Q^{-1}q/\sqrt{m\nu}\) for fixed \(c>0\). Then \(d-1=2c\sqrt{\nu/m}+c^2/m\). The test \(T_*>\zval\) has limiting power \(\pbar(\zval-c/\sqrt2)\), the asymptotic upper bound for these two simple hypotheses.
\end{prop}
\begin{proof}
Since \(\|\tau\|_1=O(\sqrt{r/m})\), the indices stay in the same affine intervals and the true contrast becomes \(\psi+Z\T\tau\). Its mean square under \(F\) gives the stated formula for \(d\). In the conditional Gaussian experiment the pooled mean shift has squared norm \(m\tau\T\bar Q\tau/2\plimto c^2/2\). The log likelihood ratio thus tends to \(\Ga(-c^2/4,c^2/2)\) under the null and the same law with opposite mean under the alternative. The Neyman--Pearson lemma gives the bound, and the sequences are mutually contiguous. Replace \(u\) in \eqref{eq:decomposition} by \(u+\tau\). The empirical gradient error and quadratic cross term are both \(\Op(\sqrt r/m)=\op(\sqrt{\nu/m})\). Contiguity preserves the ratio conclusion for \eqref{eq:c17}, so \(T_*\) converges to \(\Ga(c/\sqrt2,1)\).
\end{proof}

\subsection{An independent check with a balanced fixed design}\label{sec:walsh}

To check global optimization separately from the random-design argument, let \(s=2^k\), \(p=2s+2\). Half the observations have \(D=1\), with \(RH_j\) given by \(2s\) nonconstant columns of a Sylvester Hadamard matrix of order \(4s\), using each row equally often. The remaining observations have \(D=-1\). Balance the two signs of \(R\). Multiplication by \(R\) preserves the independent standard normal errors. In both groups \(Q_l=Q\) and \(q_l=q\). By \eqref{eq:decomposition} the fixed-support linear fit has the exact law
\begin{equation}\label{eq:ncx}
 \hd_{\rm lin}-1\ \overset{d}{=}\ \frac2m
 \left\{\chi^2_r(m\nu/2)-m\nu/2\right\}.
\end{equation}
Its variance on the \(\sqrt{2m}\) scale is \(16\nu+16r/m\). Fixing the gradient removes \(8r/m\) from the random-design variance. It also changes 48 to 40 in \eqref{eq:c17}, leaving the subtraction of 24 in \eqref{eq:cfix} unchanged. The exact quantile refers to the specified pair of boundary regressions with fixed supports.

In every draw we use the signed response means at the two values of \(D\) to choose the leading coordinate, then inspect all \(2s\) Hadamard coefficients of the signed response and retain those exceeding \(2\lambda\) in magnitude. After solving on the proposed affine pieces we check feasibility, zero active gradients, active magnitudes above \(a\lambda\) and inactive score magnitudes below \(\lambda\). Let \(\bar e_c\) denote the signed residual mean in cell \(c\). Since \(|g''|\le2\), the absolute empirical average of the product of residuals and Taylor remainders is bounded by \(\max_c|\bar e_c|\mathbb P(X\T v)^2\) for every perturbation \(v\). Thus
\[
 [4/9-2\max_c|\bar e_c|]\lambda_{\min}(\mathbb P XX\T)>1/(a-1),
\]
certifies global uniqueness by the weak convexity argument of \eqref{eq:global}, allowing all coordinates to enter. Here the sample Gram matrix has minimum eigenvalue at least one. We draw Gaussian cell sums and independent within-cell chi-square sums of squares, which avoids generating \(s^6\) rows. The program stops on any failed certificate.

\begin{table}[htbp]
\centering\small
\caption{Upper-tail boundary rejections in the balanced fixed design. Each row uses 20,000 draws. The last two columns use \eqref{eq:cfix} and \eqref{eq:ncx}, respectively.}\label{tab:common}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
\(s\)& \(\gamma\) & Scale \(4\sqrt\nu\) & \PH{} (17) & Corrected & Paired quantile\\
\midrule
128&2    &7.030\%&6.935\%&5.015\%&5.065\%\\
128&2.5  &66.095\%&61.910\%&4.430\%&5.050\%\\
512&2.5  &65.265\%&64.275\%&4.540\%&4.665\%\\
128&2.75 &100\%&100\%&3.280\%&4.890\%\\
512&2.75 &100\%&100\%&3.980\%&4.695\%\\
512&3.25 &100\%&100\%&3.445\%&5.030\%\\
\bottomrule
\end{tabular*}
\end{table}

All 120,000 trials passed the global checks. For \(s=512,\gamma=2.75\), the 20,000 rejections in 20,000 trials give a marginal two-sided \(95\%\) binomial interval of \([99.98156\%,100\%]\). The median ratio of estimated to sampling variance in that row was still 1.441. Relative convergence can be slow and the correction was conservative. The last row lies outside the range of ratio consistency. Table~\ref{tab:common} concerns fixed designs. Theorem~\ref{thm:common} covers independent random designs and \(p>m\).

\subsection{An independent random design with 1,600 observations per group}\label{sec:offset}

For an experiment that permits fitting every raw observation, take two known offsets \(g_0(t)=1+t\) and \(g_1(t)=t\) without additional fitted intercepts. Both groups have independent sign coordinates. The first coordinate has mean \(\mu=0.05\) and all others have mean zero. The errors are independent standard normals. With \(\delta=\theta_0-\theta_1\),
\begin{equation}\label{eq:ball}
 d=1+2\mu\delta_1+\|\delta\|_2^2,\qquad
 d\le1\ \Longleftrightarrow\ \|\delta+\mu e_1\|_2\le\mu .
\end{equation}
Each group has \(m=1600\) observations and \(p=40\) candidates. In group~1 the 20 odd coordinates equal 1.5 and the rest vanish. Group~0 adds the shift in Table~\ref{tab:offset}. Fit over the \(\ell_1\) ball of radius 40, using \(\lambda=\log(N)/\sqrt N\) with the actual group size \(N\) for both full and half samples. We screen the full least-squares coefficients at \(2\lambda\) in absolute value, refit, and verify the SCAD optimality conditions. For each fit a Cholesky factorization verifies positive definiteness of the empirical second moment minus \(I/(a-1)\), certifying global uniqueness. We compute both half-sample discrepancies and use \(a_n=\sqrt{\log\log m}\) in \PH{} (11).

For level control over the entire null, let \(F_l=X_l\T X_l\), let \(b_l\) be the full least-squares vector after removing the known offset, and put \(V=F_0^{-1}+F_1^{-1}\). On rank deficiency do not reject. Conditional on the designs \(b_0-b_1\sim\Ga(\delta,V)\). The ball in \eqref{eq:ball} implies \(\delta_1\le0\). Thus a directional test rejecting for \(T_1=(b_{0,1}-b_{1,1})/\sqrt{V_{11}}>\zval\) controls size throughout the null. It has no power gain in directions orthogonal to the first coordinate.

\begin{prop}[Finite-sample control in several directions]\label{prop:jointfix}
Let \(J\) contain coordinate 1 and the 19 other coordinates with largest absolute entries in \((F_0+F_1)^{-1}(F_0b_0+F_1b_1)\). Set \(W=V_{JJ}\), \(x=(b_0-b_1+\mu e_1)_J\), \(M=\mu^2/\lambda_{\min}(W)\) and \(Q_J=x\T W^{-1}x\). Let \(q_{k,\lambda}(u)\) denote the \(u\)-quantile of the noncentral chi-square distribution with \(k\) degrees of freedom and noncentrality \(\lambda\). Each of the following rules has size at most \(5\%\) over the entire null in \eqref{eq:ball}.
\begin{enumerate}[label=(\roman*)]
\item The ellipsoid test rejects if \(Q_J>q_{20,M}(0.95)\).
\item Set \(\alpha_1=0.035\) and \(\alpha_2=1-0.95/(1-\alpha_1)\). The combined test rejects if \(T_1>z_{1-\alpha_1}\) or \(Q_J-x_1^2/V_{11}>q_{19,M}(1-\alpha_2)\).
\end{enumerate}
\end{prop}
\begin{proof}
Conditional on the design, the cross covariance of the pooled estimate and the difference equals \((F_0+F_1)^{-1}(I-I)=0\). Joint normality implies that choosing \(J\) preserves the conditional law of the difference. Inside the ball the noncentrality is bounded by \(M\). Order coordinate 1 first and whiten using the lower triangular Cholesky factor of \(W\). The first whitened coordinate is \(x_1/\sqrt{V_{11}}\), independent of the remaining 19. The noncentrality for their sum of squares is at most \(M\) as well. Stochastic monotonicity of the noncentral chi-square distribution and conditional independence give the bound \(1-(1-\alpha_1)(1-\alpha_2)=0.05\).
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Random designs in 10,000 independent trials shared across rows. The first two rows give null rejection rates and the last two give power. The last three tests use known design moments and unit noise variance.}\label{tab:offset}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
\(\delta\) & \(d\) & \PH{} (11) & Directional & Ellipsoid & Combined\\
\midrule
\(0\) & 1.0000 & 58.48\%&4.99\%&4.53\%&3.91\%\\
\(-0.05e_1\)&0.9975&47.23\%&0.18\%&2.00\%&0.60\%\\
\(0.08e_1\)&1.0144&91.62\%&71.09\%&40.49\%&65.44\%\\
\(0.20e_3\)&1.0400&99.52\%&4.99\%&93.37\%&82.60\%\\
\bottomrule
\end{tabular*}
\end{table}

All 60,000 fits passed the global checks. The four cases share designs and errors, with optimality rechecked under each shift. At the boundary there were 5,848 rejections and no switches to the split proxy. The marginal \(95\%\) Clopper--Pearson interval is \([57.51\%,59.45\%]\). The mean bias was \(0.025173\), the mean conditional trace was \(0.025151\), and the leading term was \(40/1600=0.025\).

The sampling variance multiplied by \(2m\) was \(0.345\) and the mean of \PH{} (17) was \(0.640\). To see the size of these numbers, here \(Q=I\), \(q=\mu e_1\), \(r=20\) on the common active set at the boundary. Substituting in the two expansions gives \(16\mu^2+24r/m=0.34\) and \(16\mu^2+48r/m=0.64\) as leading approximations. The test overrejects even though the empirical variance estimate is high.

Formula \eqref{eq:cfix} gave \(1.32\%\) at this sample size. A rank calibration using 199 Gaussian draws on the selected support gave \(5.17\%\) at this particular boundary pair, with no guarantee over the composite null. Relative to the directional test, the combined test gained 7,793 detections and lost 32 on the orthogonal alternative, and lost a net 565 on the shift along the mean. Neither rule dominates on these two alternatives. The high alternative rejection frequencies of \PH{} (11) cannot be interpreted as a power advantage at equal size. The experiment uses known offsets. Estimating intercepts would change both the target as a function of the fitted parameters and the first-order variance.

\section{A general loss with constant first-order variance}\label{sec:weighted}

We now fix the variance in \PH{} Theorem~1 at \(4.06\) while retaining a convex parameter space, identical covariate laws, unknown supports and SCAD selection. This example uses the general loss formulation of \PH{} (3). Its failure comes from a rare large score. The squared loss used in the numerical work of \PH{} is covered separately in Section~\ref{sec:common}.

Let \(p=5m\). Both groups have independent symmetric sign covariates, identity links and parameter ball \(\|\theta\|_1\le4\). Write \(a_0=0.1\), \(b_0=0.05\), \(\lambda_P=0.17\) and
\[
 V=(1+a_0^2)/2,\qquad V_b=a_0^2/V,\qquad
 c=V\sqrt{(V-V_b)/\lambda_P}.
\]
Choose a fixed positive even function \(w\). For \(|y|<4\) let
\[
 w(y)=a_0^2+(1-a_0^2)H\left(
 \frac{\min\{\lvert |y|-1\rvert,\,\lvert |y|-3\rvert\}}{0.04}\right),
\]
using \(H\) from \eqref{eq:cg}. For \(|y|\ge4\) set \(w(y)=c\exp\{(|y|-2)^2/2\}/(|y|-2)\). The loss \(\rho(y,t)=w(y)(y-t)^2/2\) is quadratic in the fitted index. Use SCAD with shape 3.7 and tuning parameter \((\log m)^2/\sqrt m\).

Let \(Y_0=X_1(2+D)\), where \(D\) is independent of \(X\). Put \(h=\sqrt{\log m}\) and give \(D\) mass \(\lambda_P/m\) at \(h\). The pairs \(\pm a_0\) and \(\pm1\) each have total mass \((1-\lambda_P/m)/2\). Choose their respective unnormalized first moments \(x,y\) by solving
\begin{equation}\label{eq:weighted_center}
 x+y=-\lambda_P h/m,\qquad x+a_0^2y=-\lambda_P c/\sqrt m .
\end{equation}
For example \(\Prob(D=\pm a_0)=(1-\lambda_P/m)/4\pm x/(2a_0)\). The solution is \(O(m^{-1/2})\), so these probabilities are eventually positive. With \(W=w(2+D)\) we have \(\E D=\E(WD)=0\), and \(WD=c\sqrt m\) exactly at the rare atom.

Independently let \(Y_1=X_1(1+E)\), where \(E\) is independent of the design and takes values \(\pm b_m\) with equal probability. Set
\[
 b_m^2=V+b_0^2-\frac{\E[W^2D^2]}{(\E W)^2}.
\]
Since \(\E W\to V\) and \(\E[W^2D^2]\to V^2V_b+\lambda_P c^2=V^3\), we have \(b_m\to b_0\). The second group therefore has constant weight one for all sufficiently large \(m\). Begin the array at such an \(m\).

\begin{theorem}[A nonnormal score with fixed variance]\label{thm:weighted}
This model satisfies \PH{} Conditions~1--3 and both rates of \PH{} Theorem~1. The true and risk-minimizing parameters are \(2e_1\) and \(e_1\), with \(d=\Delta=1\). With probability tending to one both global SCAD solutions select exactly coordinate 1. The first-order variance equals \(4.06\) in every row and \(\V\{\sqrt{2m}(\hd-1)\}\to4.06\). Nevertheless,
\begin{equation}\label{eq:wtlaw}
 \frac{\sqrt{2m}(\hd-1)}{\sqrt{4.06}}\Rightarrow
 \frac{\sqrt{V_b+b_0^2}\,G+(c/V)(K-\lambda_P)}{\sqrt{V+b_0^2}},
\end{equation}
where \(G\sim\Ga(0,1)\) and \(K\sim\pois(\lambda_P)\) are independent. With scale \(\sqrt{4.06}\) or any consistent estimate, the limiting boundary rejection rate of \PH{} (11) at \(5\%\) is \(14.752717\%\), to the digits shown.
\end{theorem}

\begin{proof}
Both design second moments are identity matrices, and unit projections are uniformly sub-Gaussian. The mass at \(h\) is \(\lambda_P/m\), so \(\sup_m\E\exp(D^2/2)<\infty\). All other envelope bounds follow from the ball and the bounded coordinates. Equation~\eqref{eq:weighted_center} gives both the ordinary and weighted conditional mean equations. The population Hessians are \((\E W)I\) and \(I\), giving unique minimizers.

The group 0 rare count \(K_m\) satisfies \(\Prob(K_m>\log m)\le(\ee\lambda_P/\log m)^{\lfloor\log m\rfloor}\) for large \(m\). This probability decays faster than any inverse power. On the complementary event, the rare observations contribute \(O(\log m/\sqrt m)\) to each entry of the empirical Hessian and score at the truth. The remaining summands are bounded, the contributions removed from their expectations are \(O(m^{-1/2})\), and a Hoeffding bound followed by a union bound suffices. Since \(\E W\to0.505>1/2.7\), the argument of \eqref{eq:global} applies directly to this globally quadratic loss, using \(\|v\|_1\le8\). The single-coordinate candidates have slope errors \(\mathbb P_0 WD/\mathbb P_0 W\) and \(\mathbb P_1 E\). Both active magnitudes exceed the SCAD threshold and inactive scores are below half the tuning parameter in magnitude. These candidates are therefore the unique global fits except on an event of superpolynomially small probability.

Take \(L_0=e_1 WD/\E W\) and \(L_1=e_1 E\). The preceding representation and \(\mathbb P_0 W\plimto V\) imply \PH{} Condition~1. Here \(G_0=G_1=e_1\), so the first-order variance equals \(8(V+b_0^2)=4.06\). Conditional on any fixed \(K_m=k\), the ordinary contributions to the weighted score sum divided by \(\sqrt m\) have limiting mean \(-\lambda_Pc\) and variance \(V^2V_b\). Their centered sum satisfies the bounded triangular-array central limit theorem. Adding \(ck\) and using the Poisson limit and group independence gives \eqref{eq:wtlaw}. The ordinary centered sums have bounded fourth moments after normalization. The counts \(K_m\) have uniformly bounded moments of every fixed order, and \(W\ge a_0^2\). These bounds make the denominator replacement and the quadratic term in the slope difference negligible in mean square at the root-sample-size scale. The sampling variance follows. Averaging the conditional Gaussian tail over \(K\) gives the stated probability.
\end{proof}

One observable consistent variance estimate is the sum of the two unweighted residual mean squares from the weighted fits, multiplied by \(8(\htheta_{0,1}-\htheta_{1,1})^2\). The construction matches the limiting unweighted residual variances and weighted influence variances. The empirical sandwich formed from the weighted loss itself retains a random contribution \(c^2K/V^2\) in group 0 and is inconsistent. The \(14.752717\%\) limit concerns \PH{} Theorem~1 and its consistent-scale corollary.

When the rare mechanism is known, the upper \(5\%\) critical value in \eqref{eq:wtlaw} is \(2.1040941\). Truncation after \(K=31\) loses less than \(10^{-45}\) probability. With \(10^9\) observations per group, 200,000 count-based trials of the active fit gave 29,353 rejections using the known scale and normal cutoff, and 9,908 using the consistent scale and adjusted cutoff. These are computations on the active solution. The selection assertion follows from the proof.

\section{Sufficient conditions for normal calibration}\label{sec:repair}

The examples suggest checking three quantities separately. These are the tail of the scalar influence, the remainder of the distance expansion, and its size relative to the standard error. We use fixed target weights so that changes in sampling proportions leave the estimand unchanged. Set \(\hd_\omega=\sum_l\omega_l\mathbb P_l\hpsi^2\) and define
\begin{equation}\label{eq:influence}
 U_l=\frac{\omega_l}{\pi_l}(\psi^2-P_l\psi^2)
       +\frac{2(-1)^l}{\pi_l}G_l\T L_l,\qquad
 v_n^2=\sum_l\pi_l P_l U_l^2 .
\end{equation}

\begin{theorem}[Segment envelopes and a scalar Lindeberg condition]\label{thm:repair}
Suppose the sample proportions stay away from zero and \PH{} Conditions~1--3 hold. Under each population assume that the uniform envelope in Condition~2 holds along every segment joining a true coefficient to an admissible estimate in the corresponding model. Let \(s=\max(1,s_0,s_1)\), \(s^2\log^2(\ee p)=o(n)\), \(v_n^2\to v^2\in(0,\infty)\), and suppose for every \(\epsilon>0\) that
\begin{equation}\label{eq:lind}
 v_n^{-2}\sum_l\pi_l P_l\left[U_l^2
    \ind_{\{|U_l|>\epsilon\sqrt n\,v_n\}}\right]\longrightarrow0 .
\end{equation}
Then
\[
 \sqrt n(\hd_\omega-d)=n^{-1/2}\sum_{l,i}U_{li}+\op(1),\qquad
 \sqrt n(\hd_\omega-d)/v_n\Rightarrow\Ga(0,1).
\]
If \(n^{-1}\sum_{l,i}(\widehat U_{li}-U_{li})^2=\op(1)\), the empirical variances of \(\widehat U\) centered within groups and pooled with weights \(\pi_l\) consistently estimate \(v_n^2\).
\end{theorem}

\begin{proof}
Consider one sample of size \(N\asymp n\). We first bound the empirical fourth moment uniformly over random error directions. For a deterministic unit vector \(a\), arrange the values \(|a\T X_i|\) in decreasing order \(T_{(j)}\). The sub-Gaussian projection bound and \(\binom Nj\le(\ee N/j)^j\) give, for a sufficiently large constant \(C\),
\[
 \Prob\left\{\exists j:\ T_{(j)}>C\sqrt{\log(\ee N/j)+t/j}\right\}
 \le C\exp(-2t).
\]
Off this event, \(\mathbb P_l(a\T X)^4\le C'(1+t^2/N)\) by summation. Cover every coordinate sphere of dimension at most \(s\) by a \(1/2\)-net. Their total size is at most \(\exp\{C''s\log(\ee p)\}\). Take \(t=\sqrt N\), apply a union bound, and extend to each sphere by the triangle inequality for the empirical fourth norm. For any \(a\), arrange its coordinates by decreasing magnitude in blocks of \(s\). The sum of the Euclidean norms from the second block onwards is at most \(\|a\|_1/\sqrt s\). Thus with probability tending to one, simultaneously for all \(a\),
\begin{equation}\label{eq:4}
 \|a\T X\|_{\mathbb P_l,4}\le C(\|a\|_2+\|a\|_1/\sqrt s).
\end{equation}

Write \(B(X)\) for the envelope. The absolute value of coordinate \(j\) of the squared contrast gradient is bounded by \(CB^2|X_j|\). Symmetrization and a conditional Rademacher maximum bound give an expected maximum empirical deviation bounded by a constant times
\[
 \sqrt{\log(\ee p)/N}\,
 \E\!\left[(\mathbb P_l B^8)^{1/4}
           (\max_j\mathbb P_l X_j^4)^{1/4}\right].
\]
The envelope moments are bounded. Integrating the coordinate tail bound just proved from \(t=\sqrt N\) controls the other factor by Cauchy--Schwarz. Thus the empirical gradient error in maximum norm is \(\Op(\sqrt{\log(\ee p)/N})\). Multiplying by the \(\ell_1\) error in \PH{} Condition~1(i) gives \(\Op(s\log(\ee p)/n)\).

Taylor expansion of \(\psi^2\) and the segment envelope bound the pointwise remainder by \(C\sum_l B^2\{X\T(\htheta_l-\theta_l)\}^2\). By Cauchy--Schwarz, \eqref{eq:4} and the two estimation rates, its empirical average is also \(\Op(s\log(\ee p)/n)=\op(n^{-1/2})\). The projection moment bounds imply \(\|G_l\|_2=O(1)\). Substitution of \eqref{eq:alin} yields the expansion with influence \eqref{eq:influence}. The triangular-array Lindeberg--Feller theorem \cite{feller} now applies.

Finally truncate \(U_{li}^2\) at \(\epsilon^2nv_n^2\). The variance of the truncated average is \(O(\epsilon^2)\), and \eqref{eq:lind} bounds the expectation of the removed tails. Let \(\epsilon\downarrow0\). The within-group sample means are \(\op(1)\), and Cauchy--Schwarz controls the replacement by estimated influences.
\end{proof}

\begin{cor}[Possibly vanishing first-order variance]\label{cor:relative}
Retain the hypotheses of Theorem~\ref{thm:repair}, including \eqref{eq:lind}, replacing convergence to a positive variance by \(v_n>0\). Let \(R_l\) denote the vector remainder on the root-sample-size scale in \eqref{eq:alin}. If
\[
 s\log(\ee p)=o(\sqrt n\,v_n),\qquad
 G_l\T R_l=\op(v_n)\quad(l=0,1),
\]
then \(\sqrt n(\hd_\omega-d)/v_n\Rightarrow\Ga(0,1)\). If the empirical mean square of the influence estimation error is \(\op(v_n^2)\), the within-group centered variance estimate is relatively consistent.
\end{cor}
\begin{proof}
After multiplication by \(\sqrt n\) the two empirical error bounds in the preceding proof are \(\Op(s\log(\ee p)/\sqrt n)=\op(v_n)\). The remaining coefficient errors enter only through the displayed projections. Divide every influence by \(v_n\) in the Lindeberg and truncation arguments.
\end{proof}

This is a general sufficient condition. In Section~\ref{sec:common} the exact determining quantity is \(r/\sqrt{2m\nu}\) without the logarithmic factor. Equation~\eqref{eq:cmean} shows why even a standardized fourth-moment bound on the influence and identical covariate laws cannot by themselves control the remainder relative to the standard deviation.

\subsection{How to check the additional conditions}

If \(\Theta_l\) is connected, its image under \(\theta\mapsto x\T\theta\) is an interval for every fixed \(x\). The original envelope then covers every intermediate index, including for a connected nonconvex parameter space. If \(\sup_n P_l|G_l\T L_l|^{2+\eta}<\infty\) for some \(\eta>0\), the design moments and Markov's inequality imply \eqref{eq:lind} at a nonvanishing scale. For example, suppose correctly specified least squares has the usual score representation on a deterministic active set for each row, with uniformly invertible population Hessian. The projected influence is a bounded-norm deterministic projection of \(X\) multiplied by a link derivative and an error. H\"older's inequality gives the desired moment. This rules out the mechanism of Section~\ref{sec:common} in that regular subclass with a positive limiting variance.

\begin{lemma}[What a consistent empirical second moment rules out]\label{lem:scale}
Write \(U_l=A_l+B_l\) for the two terms of \eqref{eq:influence}, and suppose \(P_l(A_lB_l)=0\), \(v_n>0\), and \(\min_l n_l\to\infty\). If a ratio-consistent variance estimate satisfies
\[
 \widehat v^2=\frac1n\sum_{l,i}(A_{li}^2+B_{li}^2)+\op(v_n^2),
\]
then \eqref{eq:lind} holds. The same conclusion holds without the orthogonality assumption when the summands are \(U_{li}^2\).
\end{lemma}
\begin{proof}
Divide each summand by \(nv_n^2\) and call the result \(W_{li}\). These independent nonnegative variables have total expectation one, with \(\max_{l,i}\E W_{li}\le1/\min_l n_l\). Their sum tends to one in probability. Bounded convergence in expectation and independence give
\[
 -1+o(1)=\log\E\exp(-\textstyle\sum W_{li})
       =-\sum\E(1-\exp(-W_{li}))+o(1),
\]
since the sum of squared expectations of \(1-\exp(-W_{li})\) tends to zero. Thus \(\sum\E[W_{li}-1+\exp(-W_{li})]\to0\). For every \(a>0\) the function \(x-1+\exp(-x)\) on \(x\ge a\) is bounded below by a positive multiple of \(x\). Apply this with \(a=\epsilon^2/2\) and \(U_{li}^2\le2nv_n^2W_{li}\).
\end{proof}

For \PH{} (17), conditional centering of the score implies the orthogonality in Lemma~\ref{lem:scale}. Mean-square approximation of the two components with empirical error \(\op(v_n^2)\) suffices for the displayed representation by Cauchy--Schwarz. Within-group centering of \(A_l\) costs only \(\Op(v_n^2/\min_l n_l)\). Consequently, under the segment and rate hypotheses of Theorem~\ref{thm:repair} and \(\liminf v_n>0\), this form of variance consistency already implies normal calibration by Corollary~\ref{cor:relative}. A separately consistent scale such as the one in Theorem~\ref{thm:weighted} need not estimate the realized second moment of the influence.

\paragraph{When can the first-order variance shrink?}
For ordinary linear regression with a common identity link and a common design second moment \(Q\) satisfying \(cI\preceq Q\preceq CI\), let the conditional error variances be bounded below by \(v_0>0\). Assume the usual active least-squares influences. Write \(u=\theta_0-\theta_1\), \(G=Qu\), and \(S=S_0\cup S_1\). In the balanced model,
\[
 \sigma_n^2\ \ge\ \frac{8v_0}{C}\sum_l\|G_{S_l}\|_2^2
 \ \ge\ \frac{8v_0}{C}\frac{(u\T G)^2}{\|u\|_2^2}
 \ \ge\ \frac{8v_0c}{C}\,d .
\]
The first inequality follows by lower bounding the covariance of the active least-squares influence by \(v_0 Q_{S_l S_l}^{-1}\). The next uses \(u_{S^c}=0\). Thus a fixed positive distance precludes a vanishing scale in this linear setting.

More generally, suppose the active influence covariance in each group dominates \(c_1 I\), the link is common and \(0<a\le g'\le b\) between the true indices on the design support. If the supports are nested, one of them contains \(u\). For that group, \(u\T G_l\ge (a/b)d\) by the mean-value theorem, and \(d\ge a^2 c\|u\|_2^2\). With conditionally centered influences, \eqref{eq:sig} again bounds \(\sigma_n^2\) below by a positive multiple of \(d\). The supports in Sections~\ref{sec:common} and~\ref{sec:logistic} are nonnested. The known offsets in Section~\ref{sec:offset} also change the linear identity \(d=u\T G\).

\paragraph{The adaptive switch.}
Suppose the same influence expansion holds on both stratified halves, with common population weights and consistent scale. Let \(S_1,S_2\) denote their standardized linear terms. They are independent and asymptotically standard normal. The centered full statistic and the proxy have representations \((S_1+S_2)/\sqrt2\) and \((S_1-S_2)/\sqrt2\) up to \(\op(1)\) and hence are asymptotically independent. At a fixed interior point \PH{} (11) selects the proxy. At the boundary and under \(d=\Delta+c/\sqrt n\) it retains the boundary term, whose limit is \(\Ga(c/v,1)\). If \(\sqrt n(d-\Delta)\to+\infty\), then \(\AAda/[\sqrt n(d-\Delta)]\plimto1/v\). When both model statistics in \PH{} (12) are tight under the joint null, their diverging thresholds preserve the null limits. Using sample proportions in place of fixed target weights also requires control of \(\sqrt n(\pi_0-\omega_0)(P_0\psi^2-P_1\psi^2)\), which is negligible under the proportion rate and bounded moments.

\paragraph{A finite switching threshold.}
In the independent Gaussian experiment \(\LL\sim\Ga(b,1)\), \(\CC\sim\Ga(0,1)\), \(b\le0\), use cutoff \(c>0\) for the boundary term and \(z_{1-\alpha}\) for the proxy, with \(a_n>0\) and \(0<\alpha<1/2\). Rejection then has probability \(\pbar(c-b)+\alpha\Phi(-a_n-b)\). Set \(c=\Phi^{-1}(1-\alpha\Phi(a_n))\). The probabilities at \(b=0\) and in the limit \(b\to-\infty\) both equal \(\alpha\). The ratio of the two Gaussian densities in the derivative is increasing in \(b\), so any interior stationary point is a minimum. This gives level control in this Gaussian experiment. It does not correct the bias of Theorem~\ref{thm:good}.

\paragraph{The allocation within halves.}
Equal total sizes need not give equal group proportions. For groups of size \(m\), let half one contain \(K\) observations from group 0 and \(m-K\) from group 1, with the rest in half two. Set \(u=K/m\) and \(D_l=P_l\psi^2\). Using the two separate sample proportions adds \(\sqrt{2m}(u-1/2)(D_0-D_1)\) to the numerator of the proxy. With deterministic \(K=m/2+\lfloor m^{3/4}\rfloor\) this diverges to \(+\infty\) if \(D_0>D_1\) is fixed. For a uniformly shuffled split the hypergeometric variance gives an extra asymptotic variance of \((D_0-D_1)^2/4\). Instead use a common target weighting in both halves and multiply the proxy by \(2\sqrt{u(1-u)}\). Indeed, if \(V_l\) is the variance of the influence in a representation by group means, the full-sample variance on the root-\(2m\) scale is \(2(V_0+V_1)\). The unscaled difference of halves has first-order variance \((V_0+V_1)\{1/K+1/(m-K)\}\). This adjustment assumes data-independent splitting and cell proportions bounded away from zero.

\paragraph{Observable rare counts.}
In Proposition~\ref{prop:sign}, suppose the shock labels are observable on the regular design event and write \(Y=2a+B-q\) with success probability \(\pi\). On the branch with positive slope difference, test \(\pi\le q\). The randomized upper tail
\[
 \Prob_q(K'>K)+U\Prob_q(K'=K),\qquad K'\sim\bi(m,q),\quad U\sim{\rm Unif}[0,1]
\]
gives an exact conditional test when \(U\) is independent of the data. The binomial monotone likelihood ratio makes it most powerful in this conditional experiment. For \(m=500\) it always rejects at \(K\ge2\) and rejects with probability \(19.8426\%\) at \(K=1\), giving exactly \(5\%\) at the boundary. This calibration requires observable labels.

\subsection{A change in the SCAD fit after splitting}\label{sec:splitSCAD}

A full-sample linearization need not hold for either half.
This issue persists with an exactly stratified split, identical covariate laws
and a constant positive variance. It concerns the use of the full-sample
theorem for the two new fits on page~12 of \PH{}. We make the tuning rule
explicit. P\"otscher and Leeb \cite[Theorem~11 in the preprint]{potscher}
describe the dependence of the SCAD distribution on a moving parameter
relative to the penalty threshold. Here we use the change in slope across
that threshold to calculate the variance of a two-sample proxy after
correct selection. We do not assume this tuning rule was used in the
simulations of \PH{}.

Each group has $m=2N$ observations, divided into two independent halves of
size $N$, and $n=4N$. Let $p=5m$ and $X_j=\sqrt q\,R_j$ for independent
symmetric signs $R_j$, where $0.4\le q\le1$ is fixed. The sign sequence is independent across observations. In each group let
$Y_l=b_lX_1+\varepsilon_l$ with independent standard normal noise. On a
sample of size $r$ in one group, minimize the empirical half squared loss
plus SCAD with shape $a=3.7$ over $\|\theta\|_1\le4$, using all $p$
coordinates and $\lambda_r=2\log(r)/\sqrt r$. Choose
\[
 \max\{a/\sqrt2,1+1/q\}<c<a,\qquad
 b_0=c\lambda_N,\quad b_1=b_0+1/\sqrt q.
\]
The slopes vary with $N$, but the contrast is always $-R_1$. Thus $d=1$ is a fixed interior distance for $\Delta=2$.

\begin{prop}[Different variances after support recovery]\label{prop:splitSCAD}
The full fits satisfy \PH{} Conditions~1--3 and the two extra rates of
\PH{} Theorem~1. The full-sample first-order variance is $16$,
$\sqrt n(\hd-d)/4\Rightarrow\Ga(0,1)$ and $\hs_{17}^2\plimto16$. With probability
tending to one all six global SCAD fits are unique and select exactly
coordinate one. Nevertheless, for the rule in \PH{} (11),
\[
 \AAda\Rightarrow\Ga\left(0,\frac{1+\kappa^2}{2}\right),
 \qquad \kappa=\frac{q}{q-1/(a-1)} .
\]
At $q=1$, $\kappa=27/17$ and the limiting rejection probability at nominal
$5\%$ is $10.7596\%$. For $q=1/2$ and $q=0.4$ the corresponding limits
are $27.9684\%$ and $43.1782\%$.
\end{prop}

\begin{proof}
We first exclude all inactive coordinates globally. In one fit, write
$Q_r$ for the empirical Gram matrix, $w_r$ for the vector of empirical
averages of $X\varepsilon$ and $L_r=\sqrt{\log p/r}$. With probability
tending to one, all off-diagonal entries of $Q_r$ are at most $3qL_r$
in absolute value and $\|w_r\|_\infty\le3\sqrt q L_r$, simultaneously
for all six fits. This follows by the sign and normal tail bounds and a
union bound. The diagonal is exactly $q$.

Compare any feasible $(x,v)$ to $(x,0)$, where $x$ is the first
coordinate. Since $|x-b_l|+\|v\|_1/2\le8$ for all large $N$, the
penalized objective difference is bounded below by
\[
 \tfrac q2\|v\|_2^2+\sum_jp_{\lambda_r}(|v_j|)
       -(24q+3\sqrt q)L_r\|v\|_1.
\]
The first two terms together are at least
$\min(1,\sqrt{2q})\lambda_r\|v\|_1$. For $|v_j|\le\lambda_r$
use the linear penalty. Otherwise use $p_{\lambda_r}(|v_j|)
\ge\lambda_r^2$ and the arithmetic--geometric mean inequality.
Since $\lambda_r/L_r\to\infty$, this excludes $v\ne0$.

The remaining objective is strictly convex since $q>1/(a-1)$.
Let $z=b_l+Z/\sqrt{rq}$ be the unpenalized slope, with $Z$ standard
normal. For $z>a\lambda_r$ the solution is $z$ when feasible, and for
$(1+1/q)\lambda_r<z<a\lambda_r$ it is
\[
 \frac{qz-a\lambda_r/(a-1)}{q-1/(a-1)}.
\]
These expressions follow by solving the one-dimensional score equation.
The constraints are slack with probability tending to one. Since
$\lambda_N/\lambda_m\to\sqrt2$ and $\sqrt r\lambda_r\to\infty$,
both full fits and the two group~1 half fits are on the plateau. Both
group~0 half fits are in the second displayed regime with probability
tending to one.

The full fits therefore have influence $e_1X_1\varepsilon_l/q$ and both
estimation errors are $\Op(m^{-1/2})$. The bounded indices, sign projections
and Gaussian noise give the envelopes and moment conditions. Both supports
have size one, $p=5m$ and the design weights are exact. The active gradient
in either group before applying the sign is $-\sqrt q$. Equation~\eqref{eq:sig}
gives $16$ and the full-sample central limit theorem follows directly.
Equation~\eqref{eq:17} reduces to eight times $\hd$ times the sum of
the two residual mean squares, which tends to $16$.

Let $Z_{lh}$ be the four independent standard normal errors of the unpenalized half slopes after scaling,
$h=1,2$. Set $D_N=\sqrt q(a-c)\lambda_N/\{q(a-1)-1\}$. On the event above,
\[
 \hd_h=\left(1+D_N+\frac{Z_{1h}-\kappa Z_{0h}}{\sqrt N}\right)^2 .
\]
The term $(1+D_N)^2$ cancels when the two squared distances are subtracted. Since $D_N\to0$, substitution into
\eqref{eq:switch} yields
\[
 \CC=\tfrac12\{Z_{11}-Z_{12}-\kappa(Z_{01}-Z_{02})\}+\op(1).
\]
Here $\LL/\sqrt n\plimto-1/4$, so the proxy is used with probability
tending to one. This proves the claim.
\end{proof}

The same proof works with $\lambda_r=32\sqrt{\log p/r}$, since
$32\min(1,\sqrt{2q})>24q+3\sqrt q$ throughout the stated range.
Then the half fits also satisfy the rates in \PH{} Condition~1(i).
Their deterministic shrinkage prevents the ordinary centered score
expansion used for the full fits. The example separates full-sample
assumptions from a requirement that both halves admit the same
linearization and variance. Under the latter requirement the example
is excluded. In this particular array, using $\lambda_m$ on both halves
or refitting by least squares after selection restores the standard
normal proxy limit.

\paragraph{A fixed population at the SCAD threshold.}
For a separate example, take $q=1$, $b_0=1$, $b_1=2$ and
$\lambda_r=a^{-1}\sqrt{p/(10r)}$. This keeps the joint law of the
response and the infinite sign sequence fixed in each group. The price
is that the penalty level no longer tends to zero. The same proof removes
all inactive coordinates. Here $a\lambda_m=1/\sqrt2$ and $a\lambda_N=1$.
The true group~0 slope is exactly at the half-sample threshold.
Writing $H(z)=z$ for $z\ge0$ and $H(z)=(27/17)z$ otherwise, we obtain
\[
 \AAda\Rightarrow \tfrac12\{Z_{11}-Z_{12}-H(Z_{01})+H(Z_{02})\}.
\]
The half fits have root-$N$ estimation errors but their limiting law in
group~0 is nonlinear in the score. The upper tail at the nominal $5\%$
cutoff is approximately $7.8461\%$. We integrated
$\Phi(\{H(Z_{02})-H(Z_{01})-2z_{.95}\}/\sqrt2)$ over the two
group~0 normals by Gauss--Legendre quadrature on each half of $[-10,10]$.
Orders 48, 96 and 192 agreed to the reported precision. The excluded
mass is at most $4\pbar(10)$. Strict inflation also follows without numerical integration.
Indeed $|H(x)-H(y)|\ge |x-y|$, strictly on a set of positive probability.
For a centered normal $U$ and positive $z$, $\Prob(|U+t|>z)$ increases
strictly in $|t|$. Condition on the group~0 normals and then use symmetry.

\paragraph{A finite experiment.}
In the vanishing-penalty example we used $q=1$, $c=3.2$, $N=800$,
$p=40$ and $a_n=\sqrt{\log\log m}$. The finite experiment uses a smaller
ambient dimension than the asymptotic construction. We generated all
observations independently, retaining the same draws for the three
procedures. The full scale uses \PH{} (17), recomputed after refitting
in the last row. We fixed the trial count in advance and used $a_n$ as on page~21 of \PH{}.
Table~\ref{tab:halfSCAD} gives marginal exact binomial intervals.

\begin{table}[htbp]
\centering\small
\caption{Rejection at \(d=1\), \(\Delta=2\) with unit-variance columns. The same samples are used for all three rules.}\label{tab:halfSCAD}
\begin{tabular}{@{}lrrr@{}}
\toprule
Procedure & Rejections out of 10,000 & Rate & 95\% interval\\
\midrule
Recompute $\lambda_r$ on each half & 1,404 & 14.04\% & 13.36--14.74\%\\
Reuse the full penalty level & 539 & 5.39\% & 4.96--5.85\%\\
Refit after selection & 539 & 5.39\% & 4.96--5.85\%\\
\bottomrule
\end{tabular}
\end{table}

For each fit the minimum eigenvalue of the full empirical Gram matrix
exceeded $1/(a-1)$ by at least $0.171$. We checked the scalar solution,
all inactive score inequalities and the ball constraint. Strong convexity makes these checks sufficient for global optimality and uniqueness, up to floating-point accuracy. All fits selected the correct coordinate and all trials
used the proxy. No trial was discarded. The proxy standard deviations were 1.516,
1.005 and 1.005, in table order. For this sample size, $D_N$ is about
0.139. The linear term in the difference of squares still carries the
factor $1+D_N$, which helps explain the excess over the asymptotic rate.
The two controls illustrate this particular array.

\FloatBarrier
\section{Scope of the conclusions}

\subsection{Regularity inherited from a score representation}

In the preprint of Fan and Peng \cite{fanpeng}, Condition~(F) on page~8 imposes uniform spectral bounds on the Fisher information and moment conditions on score products and second derivatives. Their Theorem~4 on page~12 assumes (A)--(H), (B$'$), (C$'$) and \(p_n^5/n\to0\). Their Lemma~6 on page~28 invokes the hypotheses of that theorem and the relevant null to give an active likelihood-score expansion. \PH{} cite the lemma after Condition~1 as support for such an expansion under SCAD. An expansion can hold in experiments outside the hypotheses of a particular proof of it.

If \(p_n\) is the ambient dimension and \(p>n\), the dimensional restriction of Fan and Peng cannot hold. Using the selected dimension requires justification of selection and of the reduced expansion. The weak design of Proposition~\ref{prop:sign} has no bearing on regular likelihood theory. The slower-dimensional version of Theorem~\ref{thm:good} satisfies \(p^5/m\to0\) and has bounded information spectra and coordinatewise score and Hessian moments at the truth. Its disconnected sets lack ordinary open neighborhoods, however, and \eqref{eq:g} changes steeply between admissible values. We make no claim against Lemma~6. In Theorem~\ref{thm:good}, group~0 lacks the usual active likelihood-score representation. Proposition~\ref{prop:score} restores that representation while retaining the gaps. Theorem~\ref{thm:common} proves the score representation directly on a convex ball. There a shrinking first-order scale makes the quadratic term consequential.

\subsection{Implications for the tests}

\begin{table}[htbp]
\centering\small
\caption{Implications for the statements in \PH{} version~1. The numbers in the left column refer to \cite{peng}.}\label{tab:verdict}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{32mm}Y@{}}
\toprule
Statement & What the constructions establish\\
\midrule
Theorem 1 and Corollary 1 & Theorems~\ref{thm:common} and~\ref{thm:logistic} allow a convex ball, complete overlap and actual selection. Theorem~\ref{thm:weighted} treats a fixed positive variance with general loss. Appendix~\ref{sec:sign} gives a scale-free sign obstruction.\\
Theorem 2 & The normal limits in (i) and (ii) can fail at the boundary, at a fixed interior distance and along local alternatives. Proposition~\ref{prop:splitSCAD} isolates the need for compatible half-sample expansions in (i). Part (iii) needs control of the distance error. Consistency of the distance and scale suffices for (iv) at a fixed alternative.\\
Theorem 3 & Section~\ref{sec:expansion} and Appendix~\ref{sec:strong} evaluate \PH{} (13). Rejection can tend to one even with nondegenerate null limits for both model checks.\\
Proposition 1 and Theorem 4 & Condition~4 treats one critical multiple. Part (3) of the proposition needs control at other bounded multiples. The normal branches in Theorem~4(2)--(8) can fail. Appendix~\ref{sec:gating} distinguishes these from strong signals.\\
Local optimality & A Gaussian shift experiment has the stated monotone likelihood ratio. Convergence of one statistic alone need not identify the full experiment. Compare Proposition~\ref{prop:power_common} and \eqref{eq:twopoint}.\\
\bottomrule
\end{tabularx}
\end{table}

For example, the alternative \(Q_j\) in Appendix~\ref{sec:optimal} replaces the group~0 coefficient by \(1+h_j\). The laws of \(\hd\) under \(P_j\) and \(Q_j\) become close in total variation but both have a positive drift. This fact alone cannot refute a power assertion that only claims divergence. Appendix~\ref{sec:gating} treats separate examples for the model checks. An objection based on omitting the sparsity or proportion rate applies only if subsequent results are read independently of the additional rates in \PH{} Theorem~1. For fixed \(d>\Delta\), once \(\hd-d=\op(1)\) and \(\hs\plimto\sigma>0\), it follows directly that \(\AAda/\sqrt n\plimto(d-\Delta)/\sigma\).

\subsection{Conclusion}

The first diagnostic is the size of the first-order variance. With a common covariate law, a convex ball, correct selection and asymptotically normal scores, the sum of squared fitting errors can still move a plug-in distance by many standard errors. In Theorem~\ref{thm:common} this bias is measured by the conditional trace in \eqref{eq:trace}. At a nonvanishing scale, connected parameter sets and the scalar Lindeberg condition yield the positive result of Theorem~\ref{thm:repair}. For ordinary least squares with a regular active score this moment condition follows from the stated tail bounds and uniform invertibility. A general loss requires its own score analysis.
For the adaptive rule, even a well-calibrated full fit does not guarantee
that the two half fits reproduce its scale. Proposition~\ref{prop:splitSCAD}
concerns the inference from full-sample assumptions alone. Imposing the
same influence expansion on both halves, as in the discussion following
Lemma~\ref{lem:scale}, excludes this example.

Our assessment is limited to the public version \arx{2611.28892v1}. The public source archive we examined lacked the technical proof supplement cited in the paper. We could not verify a complete implementation by the authors. Any additional hypotheses governing the main theorems would need to be checked against these constructions. The analysis gives no basis for rejecting the reported simulation tables or the application data.

\begingroup\small\raggedright
\paragraph{Contribution and use of AI.}
Wentao Meng is the human contributor and reports having checked and understood parts of this work. The text is primarily AI-generated. OpenAI Codex was used for mathematical reasoning, proof development, literature checks, simulation design and implementation, numerical verification, drafting and revision. The accompanying programs reproduce selected calculations and simulations. The paper has not undergone independent peer review or formal verification.
\paragraph{Reproducibility.}
The ancillary directory \texttt{anc/} contains the programs, reference
outputs and \texttt{reproduction.json}. In that directory run
\texttt{python -B recheck.py} for the tests and short checks.
Add \texttt{-{}-full -{}-jobs 3} for the fixed-seed experiments.
The optional \texttt{-{}-download-ames} check reads the public OpenML
file in memory. See \texttt{scad\_halves.py} for Table~\ref{tab:halfSCAD},
\texttt{limit\_checks.py} for the threshold integral and the moving
logistic distance, \texttt{signed\_pair.py} for the pilot rules and
\texttt{trace\_correction.py} for the empirical corrections.
The numerical checks do not certify the analytic arguments.\par\endgroup

\FloatBarrier
\clearpage
\appendix
\noindent{\color{teal}\sffamily\bfseries PROOF APPENDIX}\par

\section{A sign obstruction independent of studentization}\label{sec:sign}

\begin{lemma}[Sign probability]\label{lem:sign}
If \(\Prob(s_n>0)\to1\) and \(\sqrt n(\hd-d)/s_n\Rightarrow\Ga(0,1)\), then \(\Prob(\hd<d)\to1/2\). For any such positive scaling the lower limit of the Kolmogorov distance to the standard normal is at least \(\liminf_n|\Prob(\hd<d)-1/2|\).
\end{lemma}
\begin{proof}
A positive scale preserves the strict inequality. Compare the left limits of the two distribution functions at zero. The exceptional denominator event changes the probability by at most its own probability.
\end{proof}

Take \(p=5m\), \(q=1/p\), \(a=\sqrt q\), \(b=\sqrt{2-q}\) and \(r=p^{-3}\). In both groups \(X=xe_1\), \(x\in\{a,b\}\), with \(P_0(x=b)=P_1(x=a)=r\). Use identity links and least squares on the slope interval \([-4,4]\). Group~0 has response \(2x+B-q\), with \(B\sim\mathrm{Bernoulli}(q)\) independent of the design. Group~1 has response \(x\). The supports agree, the regressions are correct, \(Fx^2=1\), and \(d=\Delta=1\).

\begin{prop}\label{prop:sign}
This model satisfies the stated conditions of \PH{} Theorem~1, with \(\sd^2\to8\), but
\begin{align}
 \Prob(\hd<d)&\longrightarrow \ee^{-1/5},\label{eq:sign}\\
 \sqrt n(\hd-d)/\sd&\Rightarrow \sqrt5(Z-1/5),\qquad Z\sim\pois(1/5).
 \label{eq:poisson}
\end{align}
No positive scale yields the proposed standard normal limit. With consistent scaling the limiting boundary rejection rate of \PH{} (11) at nominal \(5\%\) is \(18.1269\%\).
\end{prop}

\begin{proof}
Let \(D\) be the event that the two designs take their respective usual values \(a,b\) throughout. Then \(\Prob(D^c)\le2mr=o(1)\). On \(D\), \(K=\sum_iB_i\sim\bi(m,q)\). Apart from clipping with vanishing probability,
\begin{equation}\label{eq:direct}
 \hat\beta_0=2+\frac{K-1/5}{ma},\qquad
 \hat\beta_1=1,\qquad
 \hd=\left(1+\frac{K-1/5}{ma}\right)^2 .
\end{equation}
Since \(K=\Op(1)\), the errors in both norms are \(\Op(m^{-1/2})\). Take \(L_0=(B-q)e_1/a\) and \(L_1=0\). Equation~\eqref{eq:alin} is exact on the event just described. Boundedness gives the remaining envelope and moment conditions. Since \(G_0=G_1=e_1\) and the errors are independent of the design, \(\sd^2=8(1-q)+r(1-r)(b^2-a^2)^2\).

On \(D\), even after clipping, \(\hd<1\) holds precisely when \(K=0\) for all large \(m\). Thus the probability differs from \((1-q)^m\) by at most \(2mr\). After multiplying \eqref{eq:direct} by \(\sqrt n\) and centering, the quadratic term is \(\op(1)\). The binomial Poisson limit gives \eqref{eq:poisson}. One shock yields \(0.8\sqrt5=1.78885\ldots>\zval=1.64485\ldots\). Slutsky's lemma and \eqref{eq:switch} give the rejection limit.
\end{proof}

The Kolmogorov lower bound in \eqref{eq:sign} is \(0.31873075\ldots\) and needs no choice of level. The raw errors are bounded, but multiplication by \(1/a\) lets one observation produce a jump of constant size. Group~0 has a vanishing design second moment. Appendix~\ref{sec:strong} removes this weak identification.

\begin{table}[htbp]
\centering\small
\caption{Boundary rejections conditional on \(D\) with population scaling. The last column bounds the unconditional Bernoulli probability by allowing any decision off \(D\), rounded outwards.}\label{tab:rare}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
Group size & Symmetric shocks & Centered Bernoulli & Unconditional bounds\\
\midrule
50 & 8.674713\% & 18.159755\% & [18.159638\%, 18.160279\%]\\
500 & 8.655229\% & 18.130200\% & [18.130199\%, 18.130206\%]\\
5,000 & 8.653288\% & 18.127252\% & [18.127252\%, 18.127253\%]\\
Limit & 8.653072\% & 18.126925\% & 18.126925\%\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Fixed interior distance and local alternatives.}
Set \(\Delta=2\) and split each group equally. With probability tending to one \PH{} (11) selects \(\CC\). The two half-sample centerings cancel and \(\CC\Rightarrow\sqrt5(Z_1-Z_2)\) for independent \(Z_1,Z_2\sim\pois(0.1)\). Replacing the error by a symmetric shock with mass \(q/2\) at each of \(\pm1\) and the rest at zero gives the same limit, since negating the second half preserves its law. Both interior rejection probabilities equal
\[
 \tfrac12\left\{1-\ee^{-0.2}\sum_{k\ge0}0.1^{2k}/(k!)^2\right\}=8.653072\%\quad\text{(rounded)}.
\]
Taking the group~0 slope to be \(1+\sqrt{1+c/\sqrt n}\) and \(\Delta=1\) adds \(c/\sqrt8\) to the limit in \eqref{eq:poisson}. This covers \PH{} Theorem~2(i) and (ii). The finite rows in Table~\ref{tab:rare} enumerate only the boundary term \(\LL\). For the symmetric errors we sum over at most 20 shocks and put all omitted mass in the upper bound. For centered Bernoulli errors the conditional probability is \(1-(1-q)^m\) in these rows.

\paragraph{The estimated denominator.}
In the Bernoulli example both sets of residuals vanish on \(D\) when \(K=0\), so \eqref{eq:17} gives a zero denominator with limiting probability \(81.8731\%\). At fixed \(K=k\ge1\), \(\LL\to(k-0.2)/\sqrt k\) with this denominator. The \(18.1269\%\) assertion requires a consistent scale. One may use \(\sqrt8\) or \(\sqrt8\,|\hat\beta_0-\hat\beta_1|\), reverting to \(\sqrt8\) if the latter is zero.

\section{A shift with well-conditioned designs and consistent variance}\label{sec:strong}

We now use independent standard Gaussian errors and keep the design covariance, population information and empirical information on the fitted support well conditioned. The estimate in \PH{} (17) is consistent even for the actual sampling variance. The two groups assign very different probabilities to one design cell. Two predictions that the first sample can scarcely distinguish can differ appreciably in the second.

\subsection{A fixed link and fixed parameter sets}
For \(j=1,2,\ldots\) set
\begin{equation}\label{eq:seq}
 m_j=2^{12\cdot 2^{j-1}},\quad k_j=j+3,\quad h_j=m_j^{-3/4},
 \quad w_j=\frac{\log m_j}{\sqrt{m_j}},\quad r_j=m_j^{-2}.
\end{equation}
Thus \(h_1=2^{-9}\) and \(h_{j+1}=h_j^2\). Let \(S\) be the smooth nondecreasing step equal to zero for \(u\le0\), one for \(u\ge1\), and otherwise
\[
  S(u)=\frac{\exp(-1/u)}{\exp(-1/u)+\exp[-1/(1-u)]}.
\]
Use the same fixed inverse link in both groups,
\begin{equation}\label{eq:g}
 g(t)=t+\sum_{i\ge1}
 \left[S\left(\frac{2(t-k_i)}{k_i h_i}+\frac32\right)
       +S\left(\frac{2(t-k_i)}{k_i h_i}-\frac12\right)\right].
\end{equation}
Only finitely many terms are nonzero on each bounded interval. The function is \(C^\infty\), \(g'\ge1\), and \(|g(t)|\le3|t|+2\). There is a unit increase on either side of each \(k_i\), with an affine interval of slope one around the integer itself.

Let \(\mathcal T=\{1\}\cup\{1-h_i,1+h_i:i\ge1\}\). Take the compact sets
\begin{equation}\label{eq:params}
 \Theta_0=\{t e_1:t\in\mathcal T\},\qquad
 \Theta_1=\{t e_1+b e_2:t\in\{1,2\},\ b\in[5/4,7/4]\}.
\end{equation}
Only trailing zeros are added as the dimension increases. Set \(\theta_0=e_1\), \(\theta_1=e_1+\sqrt2\,e_2\). Thus the candidate coordinates, true supports and restrictions are fixed. We also study a one-sided set obtained by removing every \(1+h_i\) from \(\mathcal T\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.34cm,y=1.07cm,>=stealth,font=\small]
\fill[teal!9] (-.75,-.1) rectangle (-.25,2.12);
\fill[teal!9] (.25,-.1) rectangle (.75,2.12);
\draw[->,muted] (-1.37,-.18)--(1.5,-.18) node[right] {\(u\)};
\draw[->,muted] (-1.32,-.22)--(-1.32,2.42) node[above right] {\(\ g(t)-t-C_j\)};
\draw[ink,very thick] (-1.22,0)--(-.75,0)
 plot coordinates {(-0.7375,0.000000)(-0.7250,0.000000)(-0.7125,0.000005)(-0.7000,0.000138)(-0.6875,0.001051)
 (-0.6750,0.004110)(-0.6625,0.010963)(-0.6500,0.022977)(-0.6375,0.040929)(-0.6250,0.064969)
 (-0.6125,0.094743)(-0.6000,0.129570)(-0.5875,0.168620)(-0.5750,0.211038)(-0.5625,0.256038)
 (-0.5500,0.302941)(-0.5375,0.351190)(-0.5250,0.400342)(-0.5125,0.450042)(-0.5000,0.500000)
 (-0.4875,0.549958)(-0.4750,0.599658)(-0.4625,0.648810)(-0.4500,0.697059)(-0.4375,0.743962)
 (-0.4250,0.788962)(-0.4125,0.831380)(-0.4000,0.870430)(-0.3875,0.905257)(-0.3750,0.935031)
 (-0.3625,0.959071)(-0.3500,0.977023)(-0.3375,0.989037)(-0.3250,0.995890)(-0.3125,0.998949)
 (-0.3000,0.999862)(-0.2875,0.999995)(-0.2750,1.000000)(-0.2625,1.000000)}
 --(-.25,1)--(.25,1)
 plot coordinates {(0.2625,1.000000)(0.2750,1.000000)(0.2875,1.000005)(0.3000,1.000138)(0.3125,1.001051)
 (0.3250,1.004110)(0.3375,1.010963)(0.3500,1.022977)(0.3625,1.040929)(0.3750,1.064969)
 (0.3875,1.094743)(0.4000,1.129570)(0.4125,1.168620)(0.4250,1.211038)(0.4375,1.256038)
 (0.4500,1.302941)(0.4625,1.351190)(0.4750,1.400342)(0.4875,1.450042)(0.5000,1.500000)
 (0.5125,1.549958)(0.5250,1.599658)(0.5375,1.648810)(0.5500,1.697059)(0.5625,1.743962)
 (0.5750,1.788962)(0.5875,1.831380)(0.6000,1.870430)(0.6125,1.905257)(0.6250,1.935031)
 (0.6375,1.959071)(0.6500,1.977023)(0.6625,1.989037)(0.6750,1.995890)(0.6875,1.998949)
 (0.7000,1.999862)(0.7125,1.999995)(0.7250,2.000000)(0.7375,2.000000)}
 --(.75,2)--(1.23,2);
\foreach \x/\y/\lab in {-1/0/-1,0/1/0,1/2/1}{
\draw[muted,densely dashed] (\x,-.18)--(\x,\y);
\fill[teal] (\x,\y) circle (2pt);
\node[below] at (\x,-.18) {\(\lab\)};}
\node[anchor=west,align=left,text width=6.4cm,font=\small,text=ink] at (1.88,1.05)
{Set \(u=(t-k_j)/(k_j h_j)\) and \(C_j=2(j-1)\). The dots mark two admissible values and the truth. Each has \(g'=1\), although the derivative can be large in the shaded intervals.};
\end{tikzpicture}
\caption{A local view of the link. Derivative bounds at the admissible indices need not control the increment between them.}
\label{fig:link}
\end{figure}

\subsection{Observations and fits}

In row \(j\) each group has \(m=m_j\) observations. Suppress the subscripts on \(k,h,w,r\) in \eqref{eq:seq}. Draw one of three mutually exclusive cells \(A,B,J\) independently for each observation. We also use the cell labels for their indicators. Set \(u_0=r\) and \(u_1=2w-r\). In group \(l\),
\begin{equation}\label{eq:design}
 (X_1,X_2)=
 \begin{cases}
 (R,0), & A,\quad P_l(A)=1/2-u_l,\\
 (0,R), & B,\quad P_l(B)=1/2,\\
 (k,0), & J,\quad P_l(J)=u_l ,
 \end{cases}
\end{equation}
where \(R\) is a symmetric sign. The third coordinate is independent uniform on \([-1/2,1/2]\), and the others are independent symmetric signs. Use \(p=5m\) or \(p=\max(3,\lfloor m^{1/8}\rfloor)\). Each finite-dimensional support is compact and common to the two groups. The responses are
\[
 Y_l=g(X\T\theta_l)+\varepsilon_l,\qquad
 \varepsilon_l\sim\Ga(0,1),\quad \varepsilon_l\perp X .
\]
Minimize empirical half squared loss plus SCAD \cite{fanli} on \eqref{eq:params}, with shape \(3.7\) and \(\lambda=m^{-1/4}\). Every nonzero candidate coefficient exceeds \(3.7\lambda\), and each group has fixed candidate support. Thus the global fits in this appendix are constrained least-squares solutions. Here \PH{} (3) can be solved exactly without studying data-driven tuning.

\begin{theorem}[Well-conditioned designs at a fixed variance]\label{thm:good}
The two-sided model satisfies the conditions of \PH{} Theorem~1 and has \(d=\Delta=1\). The covariance and population information eigenvalues stay uniformly bounded above and away from zero. The first-order variance equals \(\sd^2=9\), \(\hs_{17}^2\plimto9\), and
\begin{align}
 \V\{\sqrt n(\hd-d)\}&\longrightarrow9,\label{eq:actual}\\
 \sqrt n(\hd-d)-\sqrt2\log m&\Rightarrow\Ga(0,9).
 \label{eq:escape}
\end{align}
Consequently \(\Prob(\hd<d)\to0\) and the boundary rejection probability of \PH{} (11) tends to one with either population scaling or \PH{} (17). The same holds for \PH{} (12) with a specific projection in \PH{} (13). For the slower-growing dimension the full empirical Gram matrix is well conditioned with probability tending to one.
\end{theorem}

\subsection{Proof of Theorem~\ref{thm:good}}

\paragraph{Step 1. Derivatives, tails and information.}
At all admissible indices on the design support \(g'=1\) and \(g''=0\). It suffices to check \(X_1=k_j\) and \(t=1\pm h_l\). If \(l=j\), the two points cross the local transitions but do not reach a neighboring transition. If \(l>j\), both lie in the central flat part of the added step. If \(l<j\), \(k_j(1\pm h_l)>k_l\) and its distance from \(k_l\) is at least \(1-(k_l+1)h_l>1/2\). The point lies on the dyadic grid of mesh \(h_l\), so its distance from any integer is either zero or at least \(h_l\). For \(i>l\), \(k_i h_i\le k_{l+1}h_l^2<h_l\). Thus the point cannot meet any other transition interval. The integers \(k_j,2k_j\) are in the flat parts of the added steps. In particular,
\begin{equation}\label{eq:gap}
 g(k_j(1\pm h_j))-g(k_j)=\pm(1+k_jh_j).
\end{equation}

An envelope is \(C(1+|X_1|+|X_2|)\). The bound \(\sup_j w_j\exp(k_j^2/C)<\infty\) gives a uniform sub-Gaussian norm. Hoeffding's lemma for the remaining independent bounded coordinates gives the same property for all unit projections. This proves \PH{} Conditions~2 and~3. The information matrix \(P_l XX\T\) is diagonal with entries \(1/2-u_l+u_l k^2,1/2,1/12,1,\ldots,1\). Subtract \(u_l^2 k^2\) from the first entry to obtain the covariance. Both spectra satisfy the asserted bounds. On the fitted support the empirical Hessian is exactly the empirical second moment and is well conditioned with high probability. For the specified \(p=o(m)\) sequence, Bernstein's inequality for squared unit projections and a \(1/4\)-net of size at most \(9^p\) show that the entire sample matrix differs from its population counterpart by \(\op(1)\) in operator norm. For \(p>m\) the full sample Gram matrix is singular by rank.

\paragraph{Step 2. Which candidate is fitted?}
Let \(N_{lD}\) count observations of type \(D=A,B,J\) in group \(l\). The chance that group 0 observes any \(J\) is at most \(mr=1/m\). Without \(J\), \(u=\hat t_0-1\) is a nearest point in \(\mathcal T-1\) to
\[
 T=\frac{\sum_{i\in A_0} X_{i1}\varepsilon_{0i}}{N_{0A}}
\]
Conditional on the design, \(T\sim\Ga(0,1/N_{0A})\). Counts of \(A,B\) in both groups deviate from expectation by a fixed fraction with exponentially small probability. For \(N_{0A}\asymp m\), \((h_j+h_{j+1})/2<|T|<(h_{j-1}+h_j)/2\) implies \(|u|=h_j\). Since \(\sqrt m h_j=m^{-1/4}\) and \(\sqrt m h_{j-1}=m^{1/8}\), we obtain
\begin{equation}\label{eq:event}
 \Prob(|u|\ne h_j)=O(m^{-1/4}) .
\end{equation}
The first row lacks an upper neighbor, immaterial to the limit. Ties have probability zero under continuous noise with positive counts. In group~1 the two leading candidates have squared prediction difference one on \(A\). A conditional Gaussian tail bound gives \(\Prob(\hat t_1\ne1)\le C\exp(-cm)\). Cell \(B\) separately determines the second coefficient, with
\begin{equation}\label{eq:best}
 \hat b=\sqrt2+\frac{\sum_{i\in B_1}X_{i2}\varepsilon_{1i}}{N_{1B}} .
\end{equation}
except with probability \(O(\exp(-cm))\). Use the compact constraints for empty cells and boundary fits. Thus \eqref{eq:alin} holds with \(L_0=0\), \(L_1=2X_2\varepsilon_1e_2\). Both rates in \PH{} Condition~1(i) hold. The support sizes are 1 and 2, so both dimensional sequences meet the additional rates of \PH{} Theorem~1.

\paragraph{Step 3. A mean-square expansion.}
The true contrast is \(\psi=-\sqrt2 X_2\), so \(\psi^2=2B\). Let \(\bar A,\bar B,\bar J\) denote the pooled cell frequencies and \(D(u)=g(k(1+u))-g(k)\). On \(\hat t_1=1\) we have exactly
\begin{equation}\label{eq:exactd}
 \hd=\hat b^2\bar B+u^2\bar A+D(u)^2\bar J .
\end{equation}
The remaining event has exponentially small probability and the function values are \(O(k)\), contributing \(o(1)\) to the mean squared error on the root-sample-size scale.

To control exceptional choices, compare group~0 least squares with the truth and discard the nonnegative fitted residual sum of squares on \(J\). This gives
\[
 N_{0A}u^2\le 2|u|\left|\sum_{i\in A_0} X_{i1}\varepsilon_{0i}\right|
               +\sum_{i\in J_0}\varepsilon_{0i}^2 .
\]
Complete the square on \(N_{0A}\ge cm\). Gaussian fourth moments, \(\E(\sum_{i\in J_0}\varepsilon_{0i}^2)^2=O(mr+m^2r^2)\), and compactness on the remaining event give \(\E u^4=O(m^{-2})\). Hence \(\sqrt n u^2\bar A\to0\) in \(L^2\).

Also \(\E\bar J=w\), \(\V(\bar J)\le w/n\), and \(|D(u)|\le Ck\). By \eqref{eq:gap} and \eqref{eq:event},
\begin{align*}
 \|\sqrt n\{\bar J D(u)^2-w\}\|_{L_2}
 &\le Ck^2\sqrt w+
      \sqrt n\,w\,\|D(u)^2-1\|_{L_2}\\
 &\le Ck^2\sqrt w+C\log m\,(kh+k^2m^{-1/8})=o(1).
\end{align*}
Here \(k=O(\log\log m)\). The mean-square bound accounts for the contribution of rare events to the actual sampling variance.

Finally let \(S_B=\sum_{i\in B_1}X_{i2}\varepsilon_{1i}\). Equation~\eqref{eq:best}, binomial concentration and Gaussian fourth moments yield
\begin{equation}\label{eq:mainrep}
 \sqrt n(\hd-1)=\sqrt2\log m+
 \sqrt n\left[2(\bar B-1/2)+\frac{2\sqrt2}{m}S_B\right]+o_{L_2}(1).
\end{equation}
Indeed, on \(N_{1B}\ge m/4\), \(\|S_B/N_{1B}-2S_B/m\|_{L^2}=O(m^{-1})\) and \(\|\hat b-\sqrt2\|_{L^4}=O(m^{-1/2})\). The product with \(\bar B-1/2\) and the quadratic error are \(O_{L^2}(m^{-1})\) before rescaling. On multiplication by \(\sqrt n\) the two bracketed terms have variances 1 and 8 and zero covariance. A joint central limit theorem and the mean-square remainder prove \eqref{eq:actual} and \eqref{eq:escape}.

\paragraph{Step 4. Consistency of \PH{} (17).}
At the truth, \(G_0=G_1=-e_2/\sqrt2\). The projected gradient vanishes on the group~0 support. Hence \eqref{eq:sig} equals \(1+8=9\) exactly. On the high-probability event \(\hat t_1=1,\ |u|=h_j\), the first two gradient entries are
\[
 \widehat G_{l,1}=u\bar A+kD(u)\bar J=\op(1),\qquad
 \widehat G_{l,2}=-\hat b\bar B\plimto-1/\sqrt2 .
\]
Even if one uses the ordinary least-squares influence estimate in group~0 in place of the zero \(L_0\) of \eqref{eq:alin}, its empirical second moment is bounded in probability and its directional weight vanishes. The second coordinate in group~1 uses only \(B\). The empirical second moment of its Hessian-adjusted score is
\[
 \frac{m}{N_{1B}^2}\sum_{i\in B_1}(Y_{1i}-\hat b X_{i2})^2\plimto2 .
\]
The two coordinates never take nonzero values simultaneously, so neither the Hessian nor the empirical score second moment has a cross term between them. The two empirical within-group variances of \(\hpsi^2\) tend to one, since the values tend to two on \(B\) and zero on \(A\), while \(J\) has bounded values on this event and vanishing frequency. Thus \(\hs_{17}^2\plimto1+8=9\). Equation~\eqref{eq:escape} yields \(\LL\plimto+\infty\) and hence \(\AAda\plimto+\infty\).

\paragraph{Step 5. A nondegenerate null limit for \PH{} (13).}
Use one projection \(X_3\) per group, the rectangular kernel and bandwidth \(b_m=m^{-1/3}\). Suppress the group index and let \(H\) be symmetric with zero diagonal and \(H_{ij}=\ind_{\{|X_{i3}-X_{j3}|\le b_m\}}\) for \(i\ne j\). For fitted residuals \(e\) the projected and Fisher statistics are
\begin{equation}\label{eq:fisher}
 T=\frac{e\T H e}{\{2\sum_{i\ne j}H_{ij}e_i^2e_j^2\}^{1/2}},\qquad
 M=-2\log\pbar(T),\quad \pbar=1-\Phi .
\end{equation}
Set \(J_H=\tr(H^2)\). The probability of a close pair is \(2b_m-b_m^2\). Counting pairs sharing indices gives variance \(O(m^2 b_m+m^3 b_m^2)\), so \(J_H/(m^2 b_m)\plimto2\). A conditional binomial tail and a union bound give maximum row sum \(\Op(mb_m)\). Given the design, \(\varepsilon\T H\varepsilon\) has the law of \(\sum_i\lambda_i(\xi_i^2-1)\) for the eigenvalues of \(H\) and independent standard normals \(\xi_i\). Since \(\|H\|_{\rm op}/\sqrt{J_H}=\Op(\sqrt{b_m})\), Lyapunov's theorem gives a standard normal limit after division by \(\sqrt{2J_H}\). The same shared-index bound with squared errors proves that the denominator with true errors divided by \(\sqrt{2J_H}\) tends to one in probability.

With high probability \(v=e-\varepsilon\) lies in one design-measurable direction, the signed \(A\) vector in group~0 and the signed \(B\) vector in group~1. Here \(\|v\|_2=\Op(1)\), \(\|v\|_\infty=\Op(m^{-1/2})\). For the corresponding unit vector \(f\) the conditional standard deviation of \(f\T H\varepsilon\) is at most \(\|H\|_{\rm op}\). The residual substitution therefore changes the numerator by \(\Op(mb_m)=\op(m\sqrt{b_m})\). The bound \(\max_i|\varepsilon_i|=\Op(\sqrt{\log m})\) makes the relative change in the squared denominator negligible. This gives \(T\Rightarrow\Ga(0,1)\) and \(M\Rightarrow\chi_2^2\). The diverging thresholds in \PH{} (12) suppress both terms with probability tending to one, so the rejection probability of \(\JJ\) tends to one. This proof uses one admissible projection, without inferring the directions used in the original simulations.\hfill\(\square\)

\begin{cor}[One-sided candidates]\label{cor:half}
Keep only the points of \(\mathcal T\) at or below 1. For scaling by \(\hs_{17}\) or 3, \(\Prob(\hd<d)\to1/4\) and \(\Prob(\AAda>z_{1-\alpha})\to(1+\alpha)/2\) whenever \(0<\alpha<1/2\).
\end{cor}
\begin{proof}
For the unconstrained error \(T\) in Step~2, \(T>0\) gives the truth and \(T<0\) gives \(1-h_j\) with conditional probability tending to one. The sign is symmetric given the design and independent of the group~1 errors. In the first case only the normal part of \eqref{eq:mainrep} remains, while the second includes the diverging positive shift. Steps~4 and 5 apply in each case. Mixing with equal weights proves the result. The actual sampling variance of this mixture differs from that of the two-sided case.
\end{proof}

\subsection{Can a level test have high power in every direction?}\label{sec:optimal}

Call the model at the truth in Theorem~\ref{thm:good} \(P_j\). Change only the first coefficient of group~0 to the admissible value \(1+h_j\) to obtain \(Q_j\). The errors and designs are unchanged. By \eqref{eq:gap},
\begin{align}
 d_{Q_j}-1&=(1/2-w)h^2+w(1+kh)^2,\nonumber\\
 {\rm KL}(Q_j^{(n)},P_j^{(n)})&=\tfrac m2\{(1/2-r)h^2+r(1+kh)^2\}.\label{eq:twopoint}
\end{align}
The first expression multiplied by \(\sqrt n\) diverges, while the second tends to zero. Pinsker's inequality gives, for any randomized test \(\varphi\),
\[
 \E_{Q_j}\varphi\le \E_{P_j}\varphi+
  \sqrt{{\rm KL}(Q_j^{(n)},P_j^{(n)})/2}.
\]
Every test of asymptotic level \(5\%\) at \(P_j\) therefore has limiting upper power at most \(5\%\) in this direction. The alternative \(Q_j\) also satisfies the rates and \PH{} Conditions~1--3. Indeed the event of selecting \(1\pm h_j\) with high probability transfers by total variation, and the true parameter changes by \(h_j=o(m^{-1/2})\). Strong local power requires further identification. Rejection tending to one under both laws does not provide a level test.

\begin{prop}[A finite-sample test in an observable direction]\label{prop:power}
Suppose the design probabilities in \eqref{eq:design}, standard Gaussian noise law and parameter sets \eqref{eq:params} are known. Let \(N=N_{1B}\), \(\widetilde b=\sum_{i\in B_1}X_{i2}Y_{1i}/N\). For \(N>0\), reject if
\begin{equation}\label{eq:fix}
 \sqrt N(\widetilde b-\sqrt{2\Delta})>z_{1-\alpha}
\end{equation}
If \(N=0\), reject independently with probability \(\alpha\). This test has finite-sample level at most \(\alpha\) over the entire distance null under correct specification, with equality at \(\Delta=1,t_0=t_1=1,b=\sqrt2\). For \(t_0=t_1=1,\ b=\sqrt{2(1+c/\sqrt n)}\), \(c>0\), the test has limiting power \(\pbar(z_{1-\alpha}-c/\sqrt8)\), the asymptotic upper bound along this path.
\end{prop}
\begin{proof}
Always \(d\ge b^2/2\), with \(b>0\). Conditional on the design, \(\sqrt N(\widetilde b-b)\sim\Ga(0,1)\) for \(N>0\). Since \(N/n\plimto1/4\), the level and power assertions follow. For the simple null and local alternative just specified, the full log likelihood ratio is
\[
 (b-\sqrt2)\sum_{i\in B_1} X_{i2}(Y_{1i}-\sqrt2 X_{i2})
             -N(b-\sqrt2)^2/2 .
\]
Under the two hypotheses it tends to normal laws of means \(-c^2/16,c^2/16\), respectively, and variance \(c^2/8\). The Neyman--Pearson lemma gives the bound, since controlling the composite null implies level control at this simple null.
\end{proof}

For \(c=4\), known design probabilities yield \(40.880\%\) local power at level \(5\%\). In the regular submodel where both leading coefficients are known to coincide, the distance procedure that estimates \(P(B)\) from the sample has limiting power \(\pbar(\zval-4/3)=37.770\%\) at the same level. Rule \eqref{eq:fix} uses this model's structure and does not check other forms of misspecification.

\subsection{Ordinary likelihood scores in both groups}\label{sec:score}

Theorem~\ref{thm:good} used \(L_0=0\). We now give both fitted parameter vectors nondegenerate first-order limits. With probability tending to one their active coordinates agree exactly with ordinary least squares after known offsets are removed. Keep the design, true coefficients, errors, penalty and sample sizes, changing only the admissible sets and the two known inverse links.

Let \(U_i\) be the union of the two open intervals of length \(k_i h_i^2\) centered at \(k_i(1\pm h_i/2)\). Compress the two increases of \eqref{eq:g} into \(U_i\). For group~1 use a link of slope one near each relevant integer with gradual rises between integers. Specifically,
\begin{align*}
 g_0^*(t)&=t+\sum_{i\ge1}\sum_{\eta=\pm1}
 S\left(\frac{t-k_i(1+\eta h_i/2)}{k_i h_i^2}+\frac12\right),\\
 g_1^*(t)&=t+S(t-2)+2\sum_{i\ge1} S\big(2(t-k_i)-1/2\big).
\end{align*}
Both links are fixed, smooth and strictly increasing. They equal the identity on \([-2,2]\) and \(g_0^*(k_j)=g_1^*(k_j)=k_j+2j-1\). Thus neither the true regression values nor \(d=1\) change. For \(I=[3/4,5/4]\) let
\begin{equation}\label{eq:holes}
 I_0=I\setminus\bigcup_{i,l\ge1}\{t:k_l t\in U_i\},\quad
 \Theta_0^*=I_0 e_1,\qquad
 \Theta_1^*=\{te_1+be_2:t\in I,\ b\in[5/4,7/4]\}.
\end{equation}
Then \(I_0\) is fixed and compact. Both links satisfy \PH{} Condition~2 on the admissible indices. The first has derivatives one and zero there, and the first two derivatives of the second are globally bounded.

\begin{prop}[Two nondegenerate score representations]\label{prop:score}
The Lebesgue density of \(I_0\) at 1 equals one. On the true support \(S_l\), write \(I_l^{\rm inf}=P_l X_{S_l}X_{S_l}\T\). Both SCAD estimates satisfy
\begin{equation}\label{eq:score}
 \sqrt m(\htheta_l-\theta_l)_{S_l}
 =(I_l^{\rm inf})^{-1}\frac1{\sqrt m}\sum_{a=1}^m
 X_{la,S_l}\varepsilon_{la}+\op(1).
\end{equation}
The scores satisfy Lindeberg's condition. Equation \eqref{eq:17} remains consistent, \eqref{eq:actual} and \eqref{eq:escape} hold, and the rejection probabilities of \PH{} (11) and (12) still tend to one.
\end{prop}

\begin{proof}
If \(k_lt\in U_i\) and \(t\in I\), then \(k_i/2<k_l<2k_i\). Each pair of indices removes length at most \(4h_i^2\) from \(I\), so levels \(j\) and higher remove at most \(8\sum_{i\ge j}k_i h_i^2\le16k_jh_j^2\). Removed intervals at level \(i\) are at distance at least \(h_i/4\) from 1. For \(l=i\) use the endpoints, and for \(l\ne i\) use \(|k_l-k_i|\ge1\). If \(h_j/4\le a<h_{j-1}/4\), the removed fraction of \((1-a,1+a)\) is at most \(32k_jh_j\to0\).

When group~0 sees no \(J\), let \(T\) be the unconstrained slope error as before. Given \(N_{0A}\asymp m\), the conditional density is at most \(\sqrt m\). The length estimate and a Gaussian tail give
\[
 \Prob(1+T\notin I_0\mid X)
 \le 2\exp(-cmh_{j-1}^2)+16\sqrt m\,k_jh_j^2 .
\]
If \(1+T\in I_0\), it is the SCAD solution. Also \(\Prob(|T|<h_j\mid X)=O(m^{-1/4})\). Thus with probability \(1-O(m^{-1/4})\), \(u=\hat t_0-1=T\) and \(h_j\le |u|<1/(4k_j)\), so group~0 crosses exactly one step.

Let \(v=\hat t_1-1\). In each group the change \(f\) in the fitted values from changing the first coefficient belongs to the span of the signed \(A\) vector and the \(J\) indicator vector. Write \(\Pi\) for projection onto this space. Least-squares comparison with the truth gives \(\|f\|_2^2\le2\langle\Pi\varepsilon,f\rangle\), with \(\|f\|_2^2\ge N_{lA}(\hat t_l-1)^2\). Given the design, \(\|\Pi\varepsilon\|_2^2\) is stochastically bounded by a chi-square variable with two degrees of freedom. Hence \(\E(u^4+v^4)=O(m^{-2})\) and \(\Prob(k|v|\ge1/4)\le C\exp(-cm/k^2)\). Since \(g_1^*\) has slope one on \(|t-k|<1/4\), with probability tending to one
\[
 v=\sum_a X_{1a,1}\varepsilon_{1a}\Big/\sum_a X_{1a,1}^2 .
\]
Combining this with \eqref{eq:best} and convergence of the second moments yields \eqref{eq:score}. Both information matrices are well conditioned and the scores have uniformly bounded fourth moments.

On the preceding high-probability event the signed contrast on \(A\) in \eqref{eq:exactd} is \(u-v\), and on \(J\) it is \(D_*=\operatorname{sgn}(u)+k(u-v)\). On the exceptional event let \(D_*\) denote the actual \(J\) contrast, which is \(O(k)\). Then
\[
 \|\sqrt n(\bar J D_*^2-w)\|_{L_2}
 \le C k^2\sqrt w+C\log m\,(k/\sqrt m+k^2m^{-1/8})=o(1),
\]
so the \(A\) contribution remains negligible in mean square and \(B\) is unchanged, proving \eqref{eq:mainrep}. The first gradient coordinate vanishes at the truth and its fitted value is \((u-v)\bar A+kD_*\bar J=\op(1)\). Hence the nonzero first-coordinate scores do not change the limit of \eqref{eq:17}. Step~5 now applies to at most three design directions, with maximal residual change \(\Op(k/\sqrt m)\).
\end{proof}

Density one at the truth coexists here with empty interior everywhere. Given an open interval inside \(I\), take \(l\) large and choose an integer \(k_i\) so that \(k_i/k_l\) belongs to its middle third. This is possible with \(i\to\infty\) because \(k_l\) ranges over all integers at least four. The deleted center \((k_i/k_l)(1+h_i/2)\) then lies in that interval. Thus the fixed set does not address connected spaces. If an interior point is required separately in each row, restrict the deletions in \eqref{eq:holes} to \(l=j\). A neighborhood of radius \(h_j/4\) about the truth remains, and the proof still applies. This alternative has row-dependent sets with no common neighborhood. The score representation alone leaves the intermediate prediction increments uncontrolled.

\subsection{Overlap and jump size}\label{sec:overlap}

Here we vary only the two-sided discrete construction of Theorem~\ref{thm:good}. Set the probabilities of cell \(J\) to \(p_{0m}\) and \(p_{1m}=2w-p_{0m}\), with \(0<p_{0m}<2w\). Allow each step of level \(j\) in \eqref{eq:g} to be multiplied by a prespecified \(c_j\in(0,1]\). This still defines a single link. Write \(c=c_j\). At admissible points \(g'=1\), \(g''=0\), while the local prediction increments are now \(\pm(c+kh)\). The rest of the design, true coefficients, candidates and SCAD rule are unchanged. In this subsection set \(\mu_m=mp_{0m}\) and use \(B_m=\sqrt2(\log m)c^2/3\) for the standardized shift.

\begin{prop}[Joint effect of overlap and jump size]\label{prop:overlap}
For \(\mu_m\to\mu<\infty\) and \(c\to c_*>0\), the limiting rejection probability of \PH{} (11) is
\begin{equation}\label{eq:overlap}
 \alpha+(1-\alpha)F(\mu,c_*),\quad
 F(\mu,c_*)=\sum_{a=0}^\infty
  \ee^{-\mu}\frac{\mu^a}{a!}\,2\pbar(c_*\sqrt a/2).
\end{equation}
For \(\mu_m\to\infty\), \(c\sqrt{\mu_m}\to t\in[0,\infty]\) and \(B_m\to B\in[0,\infty]\), the limit is
\begin{equation}\label{eq:jumpamp}
 \alpha+\{\pbar(z_{1-\alpha}-B)-\alpha\}\,2\pbar(t/2).
\end{equation}
In both cases \(\hs_{17}^2\plimto9\). The actual sampling variance of the mixture need not tend to nine.
\end{prop}
\begin{proof}
Let \(K=N_{0J}\), \(S_A=\sum_{A_0}X_1\varepsilon_0\), \(S_J=\sum_{J_0}\varepsilon_0\). Conditional on the design the last two variables are independent normals with variances \(N_{0A},K\). For the candidates \(u=\pm h\), the smaller change in the group~0 residual sum of squares from the truth is
\[
 V-2|hS_A+(c+kh)S_J|,\qquad V=N_{0A}h^2+K(c+kh)^2 .
\]
Among candidates with \(|u|\le h_{j+1}=h^2\), the minimum change lies between \(-2h^2|S_A+kS_J|\) and zero. For any remaining candidate the squared separation on \(A\) is at least \(N_{0A}h_{j-1}^2\asymp m^{1/4}\) on typical designs. A union bound on conditional normal loss differences gives probability at most \(Cj\exp(-c' m^{1/4})\) that any of these candidates improves on the truth.

The normal variable in absolute values is standard normal after division by \(\sqrt V\). Since \(\sqrt V\ge h\sqrt{N_{0A}}\), replacing the inner minimum by zero changes the decision probability by at most \(O(kh\log m)+O(m^{-K_0})\) for any fixed \(K_0>0\). Indeed, on \(|S_A+kS_J|\le k\sqrt m\log m\) and \(N_{0A}\ge c'm\), the threshold moves by at most \(Ckh\log m\). Use the bounded standard normal density. Thus the probability of selecting \(|u|=h\) is \(\E[2\pbar(\sqrt V/2)]+o(1)\). Conditional on \(K=0\) the probability tends to one. For a finite limiting mean use Poisson convergence, and for a divergent mean use \(K/\mu_m\plimto1\) and \(kh\sqrt K\le k m^{-1/4}\).

Set \(I_m=\ind_{\{|u|=h\}}\). From \eqref{eq:exactd},
\[
 \sqrt{2m}(\hd-1)/3=Z_m+B_m I_m+\op(1),
\]
where \(Z_m\) is the centered part of \eqref{eq:mainrep} divided by 3. The pooled frequency of \(J\) still has mean \(w\). The \(L^2\) error of replacement is at most \(O(k^2\sqrt w+(\log m)kh)+o(1)\). Given the design, the choice uses only the group~0 errors. For \(\mu_m\to\infty\) the conditional selection probability tends to a constant, giving asymptotic independence from \(Z_m\). For bounded means, given \(K=a\) we have \(N_{0B}\sim\bi(m-a,1/[2(1-p_{0m})])\). For each fixed \(a\) this leaves the limiting mean and variance of \(Z_m\) unchanged. Truncating \(K\) gives the same independence conclusion. Step~4 in the proof of Theorem~\ref{thm:good} still gives \(\hs_{17}^2\plimto9\). For a finite shift use continuity. For a divergent shift, rejection on \(I_m=1\) has conditional probability tending to one if this event retains positive probability. The probability of switching to the proxy tends to zero.
\end{proof}

\paragraph{What bounded density ratios rule out.}
With fixed unit jumps, a diverging expected count restores the nominal level. For all jump sizes in this family, \(w/p_{0m}=o(\sqrt m)\) suffices. Indeed,
\(B_m/(c^2\mu_m)=\sqrt2\,w/(3\sqrt m\,p_{0m})\).
On subsequences with bounded \(c^2\mu_m\), the shift \(B_m\) tends to zero. Along subsequences with \(c^2\mu_m\to\infty\) the probability of crossing a step vanishes. A uniformly bounded density ratio certainly suffices. The order cannot be relaxed in general to \(O(\sqrt m)\). Take \(L=\log m\), \(\mu_m=L\) and \(c=L^{-1/2}\). Then \(w/p_{0m}=\sqrt m\), \(t=1\) and \(B=\sqrt2/3\) in \eqref{eq:jumpamp}.

It is even possible to have \(\mu_m\to\infty\), sampling variance tending to nine and rejection tending to one. Take \(\mu_m=L^{1/4}\) and \(c=L^{-9/20}\). Then \(B_m=(\sqrt2/3)L^{1/10}\to\infty\) and \(c\sqrt{\mu_m}=L^{-13/40}\). By \(1-2\pbar(x)\le Cx\) for \(x\ge0\) and the proof above,
\[
 \Prob(I_m=0)\le C(m^{-1/4}+c\sqrt{\mu_m}+kh\sqrt m+kh\log m).
\]
Consequently \(B_m^2\Prob(I_m=0)\to0\). Replacing \(I_m\) by one in the mean-square expansion leaves a deterministic shift. This example still has a diverging density ratio. The common-law construction in Section~\ref{sec:common} works through a different mechanism.

\begin{table}[htbp]
\centering\small
\caption{Unit jumps. Each row uses 200,000 trials at \(m=2^{48}\), \PH{} (17) and stratified equal halves. The last column counts rejections added by the switch.}\label{tab:coverage}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
\(\lim\mu_m\)& Limit & Boundary term & Full \PH{} (11) & Added rejections\\
\midrule
0 &100\% &99.9935\%&99.9935\%&0\\
1 &72.6954\%&72.7765\%&73.1740\%&795\\
5 &32.9459\%&32.9340\%&33.5415\%&1,215\\
10&17.4211\%&17.3390\%&17.9250\%&1,172\\
20&7.9751\%&7.9905\%&8.4305\%&880\\
50&5.0598\%&5.0275\%&5.2160\%&377\\
\(\infty\)&5\%&4.9230\%&5.0795\%&313\\
\bottomrule
\end{tabular*}
\end{table}

The first row uses \(p_{0m}=m^{-2}\), the last \(p_{0m}=p_{1m}=w\). We draw binomial counts, minimize losses separately in each half and in the full sample, and use the threshold \(\sqrt{\log\log m}=1.87208\ldots\). At unit jump size and \(\alpha=0.05\), \eqref{eq:overlap} requires a mean of at least about \(28.1173\) for limiting rejection at most \(6\%\), and \(45.9408\) for at most \(5.1\%\). These numbers apply to this construction alone.

\section{Fixed populations and a variance estimate bounded away from zero}\label{sec:fixed}

Theorem~\ref{thm:good} allows the design law to change with dimension. Here we fix the two complete joint laws and change just one candidate coordinate with dimension. The trade-off is near collinearity.

\subsection{All coordinates on a single probability space}
Reset the sequences. For \(j\ge1\) put
\[
\begin{aligned}
 &m_j=2^{j^2+7},\quad p_j=5m_j,\quad c_j=2^{-j-2},\quad r_j=m_j^{-3},\\
 &\lambda=1/5,\quad q_j=\frac{\lambda}{m_jc_j},\quad
 a_j=\tfrac12\sqrt{\lambda/m_j},\quad \tau^2=1/10 .
\end{aligned}
\]
Draw a category \(D\) with \(P(D=0)=1/2\), \(P(D=*)=1/4\) and \(P(D=j)=c_j\). Write \(t=\ind_{\{D=0\}}\). Set \(X_1=t\), take \(X_2\) independent uniform on \([0,1]\), and set \(X_3=\ind_{\{D=*\}}\), \(X_{p_j}=z_j/j\), with all other entries zero. On \(D=0\), group 0 has \(z_j=1+a_j R_j\) with probability \(1-r_j\), and zero otherwise. Group 1 interchanges these probabilities. The signs \(R_j\) are symmetric and independent, with independent design marks across columns. On \(D\ne0\), both groups take \(z_j=-a_j\ind_{\{D=j\}}\). The supports of the finite truncations agree and are compact. Since \(\sum_j(1+a_j)^2/j^2<\infty\), every unit projection is uniformly bounded.

Use \(g_0(v)=1+v,\ g_1(v)=v\), with true parameter \(e_1\) in both groups. On \(D=j\) the group~0 error is \(q_j-B_j\), \(B_j\sim\mathrm{Bernoulli}(q_j)\), and on \(D=0\) it is zero. The group~1 error is \(\tau R\) on \(D=0\) and zero on \(D=j\). On \(D=*\) both groups have independent symmetric sign errors. All added noises are independent of the design given the category. Thus the means are correctly specified, errors are bounded, \(\psi\equiv1\) and \(d=1\) throughout.

At stage \(j\), observe the first \(p_j\) coordinates. Group~0 uses columns 1 and \(p_j\), and group~1 uses only column 1. Fit by least squares over the corresponding \(\ell_1\) balls of radius 4 with the specified known offsets.

\begin{theorem}[Joint limit under fixed populations]\label{thm:fixed}
The preceding model satisfies the conditions of \PH{} Theorem~1, with \(\sd^2\to8.4\). For independent \(K\sim\pois(1/5)\) and \(G\sim\Ga(0,1)\),
\begin{equation}\label{eq:joint}
 \left(\sqrt n(\hd-1),\hs_{17}^2\right)
 \Rightarrow\left(\sqrt{40}(1/5-K)+\sqrt{0.4}\,G,\ 0.4+40K\right).
\end{equation}
Hence \(\Prob(\hs_{17}^2>c)\to1\) for \(0<c<0.4\). At \(\Delta=1\), using \PH{} (17) in \PH{} (11) gives a limiting rejection probability at least \(\ee^{-1/5}\Phi(2-\zval)=0.52297248147\ldots\).
\end{theorem}

\begin{proof}
Suppress the stage index, writing \(a=a_j,q=q_j,m=m_j,c=c_j\). Let \(E\) be the event that both groups have their usual design marks throughout for column \(p_j\). Then \(\Prob(E^c)\le2mr_j\). In group~0 put \(W=(t-z)/a\) and write the fit as \(1+At+HW\), corresponding to coefficients \(\theta_1=A+H/a,\ \theta_p=-jH/a\) within that group. Let \(N_0,N_j\) be the counts in group~0 of categories 0 and \(j\), \(\bar R\) the average of the signs in category 0, and \(N_1\) the count of category 0 in group~1. Denote the group~1 slope error by \(v\). On \(E\), group~0 has \(W=-R_j\) on category 0, one on \(j\), and zero elsewhere. Orthogonalizing the normal equations gives
\begin{equation}\label{eq:normal}
 \widehat H=\frac{qN_j-K_m}{M},\quad
 M=N_0(1-\bar R^2)+N_j,\quad \widehat A=1+\bar R\widehat H,\quad
 v=\frac{\tau}{N_1}\sum_{i:D_i^{(1)}=0}R_i ,
\end{equation}
where \(K_m\) counts group~0 shocks in category \(j\). Unconditionally, \(K_m\sim\bi(m,\lambda/m)\), \(qN_j\plimto\lambda\) and \(M/m=1/2+c+\Op(m^{-1/2})\). Since \(\widehat H=\Op(m^{-1})\), both solutions are interior with probability tending to one. Group~0 has errors of order \(\Op(j/\sqrt m)=\Op(\sqrt{\log p/m})\) in both norms. In the original coordinates use
\[
 L_0=(e_1-j e_p)\frac{\ind_{\{D=j\}}\varepsilon_0}{a(1/2+c)},\qquad
 L_1=2t\varepsilon_1e_1 .
\]
The event \(D=j\) is identified by \(t=0,z=-a\). Replacing \(M\) by \(m(1/2+c)\) incurs a vector error of order \(\Op(j/\sqrt m)=\op(1)\) on the root-sample-size scale. Also \(\sqrt m(\widehat A-1)=\op(1)\), proving \eqref{eq:alin}. Since \(F(t-z)=1/4+ac\) and \(Ft=1/2\),
\[
 \sd^2=8\,\frac{(1/4+ac)^2}{a^2(1/2+c)^2}cq(1-q)+4\tau^2\longrightarrow8.4 .
\]
The prediction perturbations are \((\widehat A-1)t+\widehat H W\) and \(vt\). Their squared increments are negligible on the root-sample-size scale. In the pooled sample \(\overline{t-z}=1/4+ac+\Op(m^{-1/2})\) and \(\bar t\plimto1/2\). This gives the first coordinate of \eqref{eq:joint}, with the independent Gaussian term coming from \(-\sqrt{2m}v\).

Both group~0 columns enter with probability tending to one since \(qN_j\plimto0.2\) and \(K_m\) is integer-valued. The scalar quadratic form in \eqref{eq:17} is invariant under invertible linear reparametrization. Set \(g_A=\overline{\hpsi t}\), \(g_H=\overline{\hpsi W}\). Then \(g_A\plimto1/2\), \(ag_H\plimto1/4\). With group~0 fitted residuals \(e_i\), orthogonalization of \eqref{eq:normal} gives
\begin{equation}\label{eq:weight}
 \widehat G_0\T\widehat L_{0i}
 =\left[\frac{m g_A}{N_0}t_i+
 \frac{m(g_H+\bar Rg_A)}{M}(W_i+\bar R t_i)\right]e_i .
\end{equation}
The second coefficient is \((1+\op(1))/(2a)\). Category 0 residuals are \(\Op(m^{-1})\) uniformly and contribute \(\op(1)\) to the average squared score. The contribution of observations without a shock in category \(j\) is \(\Op(cq^2/a^2)=\Op((mc)^{-1})=\op(1)\). Each shock contributes \(8/\lambda+\op(1)\) after multiplication by \(8/m\). The remaining scores vanish. Thus group~0 contributes \(40K_m+\op(1)\) to \eqref{eq:17}. In group~1 the mean squared centered residual in category 0 tends to \(\tau^2\), so the contribution tends to \(8(1/2)^2\cdot2\tau^2=0.4\). The fitted squared contrast is uniformly close to one, and the design variance tends to zero. This proves the joint limit.

Put \(p_k=\ee^{-1/5}(1/5)^k/k!\). The conditional limiting laws are continuous and \PH{} (11) retains \(\LL\) with probability tending to one at the boundary. The limiting rejection probability is
\begin{equation}\label{eq:mixture}
 \sum_{k=0}^{\infty}p_k
 \pbar\left(\frac{\zval\sqrt{0.4+40k}-\sqrt{40}(1/5-k)}{\sqrt{0.4}}\right).
\end{equation}
Keeping \(k=0\) gives the lower bound.
\end{proof}

\paragraph{Interpretation and calibration.}
The total contribution of \(k\ge1\) in \eqref{eq:mixture} is about \(5.71\times10^{-134}\). The studentized limit has probability about \(19.9895\%\) below zero, so no consistent positive scale restores normality. With population scale \(\sqrt{8.4}\) the upper-tail rejection probability is only about \(1.25\times10^{-8}\). For this known mechanism, replacing the cutoff in \eqref{eq:mixture} by \(3.54585216\) gives limiting upper-tail probability \(5\%\). This value depends on the rare intensity and ordinary noise level. The inconsistent \(\hs_{17}\) in this appendix does not test the premise of \PH{} Corollary~1.

\section{Numerical checks for the appendix constructions}

\subsection{Calculations from sufficient statistics}

Theorem~\ref{thm:good} was checked with a fixed 200,000 repetitions per row. Given the three counts, the signed Gaussian sum in each cell is normal and the remaining sum of squares is independently chi-square. These statistics reconstruct least squares, \PH{} (17) and \eqref{eq:fix} without generating irrelevant columns. For the first row we also checked the raw matrices and unreduced score quadratic form. The simulation conditions on no \(J\) in group 0, changing unconditional probabilities by at most \(1/m\). We count a boundary rejection only when both fits are defined and the first coefficient in group~1 is one, retaining other trials in the denominator. Scale 3 is the population value. Boundary rejections are sufficient for \PH{} (11) and exclude extra rejections through the proxy.

\begin{table}[htbp]
\centering\small
\caption{Boundary tests with well-conditioned designs. One and two sides describe the candidate sets. Every test uses the upper tail. The scale 3 and median columns use two-sided sets.}
\label{tab:good}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
\(m\) & One side & Two sides & Scale 3 & Median \(\hs_{17}^2\) & Rule \eqref{eq:fix}\\
\midrule
\(2^{12}\) & 49.6440\% & 94.7120\% & 95.8790\% & 13.711652 & 5.0110\%\\
\(2^{24}\) & 52.1360\% & 99.5920\% & 99.5920\% & 9.007213 & 5.0035\%\\
\(2^{48}\) & 52.3230\% & 99.9925\% & 99.9925\% & 8.999998 & 5.0435\%\\
Limit & 52.5000\% & 100\% & 100\% & 9 & 5\%\\
\bottomrule
\end{tabular*}
\end{table}

In the last simulated row, two-sided candidates gave 199,985 direct rejections out of 200,000, with marginal Clopper--Pearson \(95\%\) interval \(99.9876\%\)--\(99.9958\%\). Rule \eqref{eq:fix} gave 10,087 rejections with interval \(4.9480\%\)--\(5.1403\%\). The empirical mean and variance of \(\sqrt n(\hd-1)\) were \(47.0582\) and \(9.1517\), with leading theoretical mean \(47.0524\). The mean-square argument in \eqref{eq:mainrep} establishes variance convergence.

For Proposition~\ref{prop:score} we used independent seeds and 200,000 trials per row. Conditional on \(N_{0J}=0\), we recorded sufficient boundary rejections of \PH{} (11). We required positive fitting counts, \(h_j\le|T|<1/(4k)\), no deletion of \(1+T\) through level 3, feasibility of the group~1 second coefficient, and \(64k^2\|\Pi\varepsilon_1\|_2^2<N_{1A}\). The last condition places the global first-coordinate solution in group~1 in the affine interval. The probability of a deletion at level 4 or higher is at most \(16\sqrt m\,k_4h_4^2<10^{-33}\) by the length bound. The counts were 69,967, 198,185 and 199,980. The first row has particularly stringent sufficient conditions. For the last row, \(99.9900\%\), subtracting \(1/m\) and the unchecked interval bound from the lower endpoint of the two-sided \(95\%\) interval gives a one-sided \(97.5\%\) lower confidence bound of \(99.9845\%\) for unconditional rejection. Rule \eqref{eq:fix} rejected 9,974 times, or \(4.9870\%\).

For Theorem~\ref{thm:fixed}, an independent calculation used 200,000 repetitions per row, one million in total. From the counts, signs and shocks in \eqref{eq:normal} and the weights in \eqref{eq:weight}, we counted direct rejections with \(K_m=0\), a positive denominator and interior fits. Fixing design marks at the usual values changes event probabilities by at most \(2/m^2\). The intervals in Table~\ref{tab:fixed} measure Monte Carlo error only.

\begin{table}[htbp]
\centering\small
\caption{A sufficient rejection event under fixed populations with bounded background noise. The median is for the estimated variance conditional on \(K_m=0\).}
\label{tab:fixed}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
\(m\) & Count & Frequency & Marginal \(95\%\) interval & Median\\
\midrule
\(2^{11}\) & 89,259 & 44.6295\% & [44.4115\%, 44.8477\%] & 0.424153\\
\(2^{16}\) & 97,311 & 48.6555\% & [48.4362\%, 48.8748\%] & 0.403319\\
\(2^{23}\) & 100,989 & 50.4945\% & [50.2751\%, 50.7139\%] & 0.400251\\
\(2^{32}\) & 102,468 & 51.2340\% & [51.0147\%, 51.4533\%] & 0.400011\\
\(2^{43}\) & 103,333 & 51.6665\% & [51.4472\%, 51.8857\%] & 0.400000\\
\bottomrule
\end{tabular*}
\end{table}

\section{Model checks under local misspecification}\label{sec:gating}

We give the details behind the last two test-related rows of Table~\ref{tab:verdict}. The first example uses the specific Fisher statistic of \PH{} (13). The last example concerns the quantifiers in \PH{} Condition~4 for a general model statistic.

\subsection{A Fisher statistic that satisfies Condition 4}

Let \(p=5m,\ q=0.4/m,\ r=p^{-3},\ a=\sqrt{2q},\ b=4-a\). Use \(X=(x,U,0,\ldots,0)\) with \(U\) uniform on \([0,1]\), independent of \(x\) and the errors. Both populations have \(x=0\) with probability \(1/2\). Otherwise group 0 draws \(a,b\) with probabilities \(1-r,r\), and group 1 reverses the probabilities. Write \(C=\ind_{\{x=0\}}\) and \(A=1-C\). Fit a slope in \([-4,4]\) by least squares with links \(g_0(t)=1+t\) and \(g_1(t)=t\). The data follow
\[
 Y_l=g_l(\beta_l x)+\delta_l C+\varepsilon_l .
\]
On \(C=1\) both groups have independent standard normal errors. On \(A=1\) group~0 has error \(B-q+qV/4\), with independent \(B\sim{\rm Bernoulli}(q)\), \(V\sim{\rm Unif}[-1,1]\), and group~1 has error zero. The shift \(\delta_l C\) cannot be fitted by a slope. Since \(xC=0\), it leaves the population minimizer and all slope fits unchanged. The common support is compact, the true or risk-minimizing slopes are sparse, the errors are uniformly sub-Gaussian and the prediction envelopes are bounded.

Take \(\beta_1=1\), \(\beta_0=1+u\). As \(Fx=1\) and \(M_2=Fx^2=(a^2+b^2)/4\), we have \(d=1+2u+M_2u^2\). For \(d=1+c/\sqrt n\), choose \(u=(c/\sqrt n)/(1+\sqrt{1+M_2 c/\sqrt n})\). With probability tending to one all nonzero designs take the usual values. Then the group~1 slope is exact and the unconstrained group~0 slope error is \(\sum_i A_{0i}\varepsilon_{0i}/(aN_0)\) for \(N_0=\sum_i A_{0i}\). The vector \(L_0=2A\varepsilon_0e_1/a\) has mean zero and first-coordinate variance \(2[q(1-q)+q^2/48]/a^2\to1\). Replacing \(m/(2N_0)\) by one costs \(\op(1)\) in \eqref{eq:alin}, and \(L_1=0\). Clipping is asymptotically inactive. The same expansion holds in stratified halves. For \(u=O(n^{-1/2})\) we have \(\sd^2\to8\), and
\[
 \frac{\sqrt n(\hd-d)}{\sqrt8}=\sqrt5(K-0.2)+\op(1),
 \qquad K=\sum_i A_{0i}B_i\sim\bi(m,0.2/m).
\]
Indeed \(qN_0\plimto0.2\), the sum of the added uniform noises is \(\Op(q\sqrt m)\), and the pooled first and second design moments have bounded root-sample-size errors.

For the model check project onto \(U\), use a rectangular kernel with bandwidth \(h=m^{-1/3}\), and set \(R_m=m^2h\). Write \(T,M\) as in \eqref{eq:fisher}. On nonzero designs the group~1 residuals vanish, and the group~0 residual vector has \(\ell_1\) norm \(\Op(1)\), since before centering its absolute sum is bounded by \(K+5mq/4\). The largest neighborhood size is \(\Op(mh)\) and the largest absolute control error is \(\Op(\sqrt{\log m})\). Terms involving nonzero designs contribute \(\Op(mh\sqrt{\log m}+1)=\op(m\sqrt h)\) to the numerator and \(\Op(mh\log m+1)=\op(m^2h)\) to the squared denominator, uniformly for bounded shifts.

For either group omit its index, put \(H_{ij}=C_i C_j\ind_{\{|U_i-U_j|\le h\}}\) off the diagonal and \(H_{ii}=0\). Let \(Z\) denote independent standard normals on the controls, extended independently elsewhere, and \(J=\tr(H^2)\). The shared-index variance bound of Step~5 in Appendix~\ref{sec:strong} gives
\[
 \frac{J}{m^2h}\plimto\frac12,\qquad
 \frac{2\sum_{i\ne j}H_{ij}(Z_i+\delta)^2(Z_j+\delta)^2}{m^2h}
 =(1+\delta^2)^2+\op(1).
\]
The numerator on the controls is \(Z\T HZ+2\delta\mathbf1\T HZ+\delta^2 J\). The first term divided by \(\sqrt{2J}\) tends to a standard normal as \(\|H\|_{\rm op}/\sqrt J=\Op(\sqrt h)\). The second divided by \(m\sqrt h\) is \(\Op(|\delta|\sqrt{mh})\), which vanishes at \(\delta=R_m^{-1/4}\) and is negligible compared with the signal when \(R_m\delta^4\to\infty\). Since \(-2\log\pbar(t)\sim t^2\) as \(t\to\infty\), for \(G\sim\Ga(0,1)\) we obtain
\[
\begin{array}{ll}
 \delta=0 & M\Rightarrow\chi^2_2,\\
 \delta\ne0\ \text{fixed} & M/R_m\plimto\delta^4/[4(1+\delta^2)^2],\\
 \delta\to0,\ R_m\delta^4\to\infty & M/(R_m\delta^4)\plimto1/4,\\
 \delta=R_m^{-1/4} & M\Rightarrow-2\log\pbar(G+1/2).
\end{array}
\]
This verifies all three parts of Condition~4 for the specified deviation and projection.

Take model thresholds \(2\log m\) and the consistent distance scale \(\sqrt8\). Under either zero or critical shifts the model terms vanish after thresholding with probability tending to one. No independence between the two tests is required. Set \(u=0,\Delta=2\) and impose the critical shift in group 0, group 1 or both. The three below-threshold cases of \PH{} Theorem~4(2)--(4) have limit \(\sqrt5(Z_1-Z_2)\) for independent \(\pois(0.1)\) variables. For \(\Delta=1,\ d=1+c/\sqrt n\), take \(c=1/2\) and impose the critical shift in neither, either or both groups. The four local cases of \PH{} Theorem~4(5)--(8) have limit \(c/\sqrt8+\sqrt5(Z_0-0.2)\) with \(Z_0\sim\pois(0.2)\). These results concern the normal branches. A sufficiently large positive model contribution can still force rejection.

\subsection{A missing quantifier in the threshold condition}

Condition~4(ii) concerns \(R\delta^4\to\infty\), and (iii) treats \(\delta=R^{-1/4}\). To see why this does not cover all bounded multiples, let \(x\) equal zero or one equiprobably, with a through-origin slope, independent symmetric sign errors, and a shift \(\delta\) at \(x=0\). Define an observable model statistic by
\[
 H=m^{-1/2}\sum_i\ind_{\{x_i=0\}}Y_i,\qquad
 M=H^4+m\ind_{\{\exists i:\ x_i=0,\ Y_i\in\{-1+2/\sqrt m,1+2/\sqrt m\}\}} .
\]
Use \(R=m^2,\ b_m=2\log m\). Under the null \(H\Rightarrow\Ga(0,1/2)\). For fixed nonzero \(\delta\), \(M/R\plimto\delta^4/16\). If \(\delta\to0\) and \(\sqrt m\delta\to\infty\), the indicator is eventually zero and \(M/(R\delta^4)\plimto1/16\). At \(\delta=m^{-1/2}\), \(M\) tends to the fourth power of a \(\Ga(1/2,1/2)\) variable. All three requirements hold. At \(\delta=2/\sqrt m\), however, \(R\delta^4/(16b_m)\to0\) and the added \(m\) appears with probability \(1-2^{-m}\), violating the conclusion of \PH{} Proposition~1(3). Tightness for every sequence with \(R\delta^4=O(1)\) repairs this implication. For a sequence below threshold by a fixed relative gap, take subsequences on which \(R\delta^4\) stays bounded or tends to infinity and apply this extra condition or part~(ii), respectively.

\section{Proof of Theorem~\ref{thm:logistic} and an empirical correction}\label{sec:logproof}

\subsection{Global selection and standardization}\label{sec:logselection}

For \(\chi=0\) in \eqref{eq:logdesign}, the second moment of \(X/16\) has eigenvalues in \([1/2,9/2]\). For \(\chi=1\) both the change of basis and its inverse have operator norm at most \(1+1/\sqrt s\). The covariates are centered, uniformly sub-Gaussian in unit directions and bounded by 48 coordinatewise. The true indices are at most \(2\beta+o(1)\) in absolute value. The population Hessian, which is also the score covariance, has minimum eigenvalue at least \(128 A^2+o(1)>1/(3.7-1)\) in the Gaussian case, and \(128 A+o(1)\) in the Bernoulli case. The upper bounds follow in the same way. The sigmoid and both derivatives are bounded globally. The errors meet the required tail bounds and \(r^2(\log p)^{7/3}=o(m)\) for \(r=s+1\).

We justify global selection, since a restriction to the active coordinates before fitting could change this conclusion. Let \(L=\sqrt{\log m/m}\) and fix any \(K>0\). All bounds with subscript \(K\) in this argument hold outside events of probability \(O(m^{-K})\). Write \(\theta_*\) for one true parameter, \(I\) for its population Hessian, \(\ell_m\) for the unpenalized empirical loss, and \(S\) for its support. At the truth the empirical score and the largest entrywise difference of the empirical Hessian from \(I\) are \(O_K(L)\). The same bound holds for the empirical raw second moment and the matrix \(\mathbb P[(1+|\varepsilon|)XX\T]\) relative to their expectations. This follows by a union bound using bounded covariates and Gaussian or bounded errors. The latter population matrix has bounded operator norm.

For Gaussian responses use the localization argument of Section~\ref{sec:oracle}, now with a fixed positive lower bound for \(g'\) on \([-12,12]\). For Bernoulli responses, Taylor's formula for the log likelihood gives a quadratic lower bound with the same minimum derivative and an empirical score term bounded by \(O_K(L)\|\theta-\theta_*\|_1\). Thus in both cases all global penalized minimizers satisfy
\[
 \|\theta-\theta_*\|_2^2+\sum_jp_\lambda(|\theta_j|)
 \le C_K(L+r\lambda^2).
\]
The small and large coordinate argument of Section~\ref{sec:oracle} gives \(\|\theta-\theta_*\|_1=o(1)\), uniformly over these minimizers. For every \(v\) and nearby \(\theta\) the bounded derivatives of the loss in the index, up to the factor \(C(1+|\varepsilon|)\), give
\begin{align}
 |v\T\{\nabla^2\ell_m(\theta)-I\}v|
 &\le C_K L\|v\|_1^2+
 C\|\theta-\theta_*\|_1\,\mathbb P[(1+|\varepsilon|)(X\T v)^2]\nonumber\\
 &\le C'_K L\|v\|_1^2+C'\|\theta-\theta_*\|_1\|v\|_2^2.\label{eq:hesslog}
\end{align}

On \(S\) the loss therefore has a unique interior critical point \(\tilde\theta\) in a ball of Euclidean radius \(C_K\sqrt r L\) about the truth. Indeed \(rL=o(1)\) gives strict convexity on this ball, and the quadratic lower bound there exceeds the linear term on its boundary for a sufficiently large constant. Extend by zeros. Taylor expansion of its score gives
\begin{equation}\label{eq:logscore}
 (\tilde\theta-\theta_*)_S=-I_{SS}^{-1}\nabla_S\ell_m(\theta_*)+
 O_K(r^{3/2}L^2)
\end{equation}
in Euclidean norm, using \eqref{eq:hesslog} on the restricted block. Each coordinate of the leading term is \(O_K(L)\) simultaneously. In fact it is an average of centered scores projected in deterministic bounded-norm directions and the scores have uniformly bounded sub-exponential projection norms. For inactive row \(j\) the score at \(\tilde\theta\) has leading term
\[
 \nabla_j\ell_m(\theta_*)-I_{jS}I_{SS}^{-1}\nabla_S\ell_m(\theta_*).
\]
The remainder is \(O_K(r^{3/2}L^2)\) uniformly by applying \eqref{eq:hesslog} on \(S\cup\{j\}\). The same projection bound applies, and \(r^{3/2}L^2=o(L)\).

The candidate is interior, the inactive scores are \(O_K(L)\) and \(d_{\min}=\min_{j\in S}|\tilde\theta_j|\) satisfies \(d_{\min}/\lambda\to\infty\). For any global solution write \(v=\hat\theta-\tilde\theta\). The segment lies in the localized region. Integrating \eqref{eq:hesslog} gives
\[
 \ell_m(\hat\theta)-\ell_m(\tilde\theta)
 \ge c\|v\|_2^2-C_K L\{\|v\|_1^2+\|v_{S^c}\|_1\}
 \ge (c-o(1))\|v\|_2^2-C'_K L\|v_{S^c}\|_1
\]
for some \(c>0\). The last bound uses \(\|v\|_1^2\le2r\|v\|_2^2+2\|v\|_1\|v_{S^c}\|_1\), bounded diameter and \(rL=o(1)\).

On the active set a penalty decrease costs a displacement of at least \(d_{\min}-3.7\lambda\) in the affected coordinate. Since each decrease is at most \((3.7+1)\lambda^2/2\), the total possible decrease is \(o(1)\|v_S\|_2^2\). Off the support,
\[
 p_\lambda(|x|)+(c/2)x^2\ \ge\ \min\{1,c/2\}\lambda|x|
\]
by separating \(|x|\le\lambda\) from \(|x|>\lambda\). Since \(L=o(\lambda)\), the penalized difference is strictly positive for \(v\ne0\). Thus the candidate is the unique global optimum. This proves selection, the two estimation rates and the score expansion since \(\sqrt m\,r^{3/2}L^2=o(1)\). Taking \(K\) large makes exceptional events negligible in any fixed polynomial moment estimate below, using compactness, bounded predictions and the score moments.

\paragraph{Unit-variance columns.}
This argument only needs a positive lower information bound. Let \(D_X\) be the diagonal matrix of population standard deviations of \(X\). Fit all coordinates of \(D_X^{-1}X\) with the same SCAD tuning on \(\{\|b\|_1\le4\}\) and truth \(b=D_X\theta\). For \(\chi=0\) the design covariance is the identity except for the leading correlation \(4/5\), so its spectrum lies in \([1/5,9/5]\). For either \(\chi\) the leading standard deviations are \(16\sqrt{5/2+\chi/(2s)}\) and the others are \(16/\sqrt2\). The true norm is \(\beta\sqrt{5/2}+\chi\beta/\sqrt2+o(1)<4\). The minimum signal still dominates \(\lambda\). The rescaled covariates are bounded by 2, and the information spectrum remains uniformly positive and bounded. The preceding proof applies on the new ball. After recovery the restricted critical points agree under the change of coordinates, and the distance, scalar influences and plug-in variance are invariant. Thus Theorem~\ref{thm:logistic} also holds with these standardized columns.

\subsection{The population terms}

Work on the active sets in the unscaled coordinates before the subtraction of the block means. Each transformation is invertible on its own active block, with operator norm and inverse norm bounded uniformly. Scalar quadratic forms and the traces below are invariant under these blockwise transformations. Let \(Z_l\) denote the active covariates in this basis, with first coordinate \(U\) or \(V\) and remaining block \(W_{J_l}\). For the stacked active parameter, put
\[
 a(X)=\nabla\psi,\quad f(X)=\psi a(X),\quad G=F f,\quad
 H=F[aa\T+\psi\nabla^2\psi],\quad \Gamma=\Cov_F(f).
\]
These gradients include the sign of the second regression. Let \(\Sigma\) be block diagonal with entries the inverse active information matrices in this basis, and set
\begin{equation}\label{eq:traces}
 B_s=\tr(H\Sigma),\qquad
 K_s=\tr(\Gamma\Sigma)+\tr\{(H\Sigma)^2\},\qquad
 \sigma_n^2=\V_F(\psi^2)+8G\T\Sigma G .
\end{equation}
The last identity uses the conditional mean-zero score.

Set \(a_s=\sqrt s\,t\). At \(t=0\) the leading coordinates of \(G\) vanish by \(2A=B\). Their perturbations are \(O(a_s^2)\) by symmetry. Each of the \(s\) nuisance coordinates of \(G\) in group~0 equals \(C_0t/2+O(st^3)\), and those in group~1 equal \(C_1 k_s t/2+O(st^3)\). For instance, in the first block differentiate the conditional squared distance on \(D=1\) with respect to the common coefficient \(t\) of \(S_0\), keeping the coefficient of \(S_1\) fixed. Divide by \(2s\) and include the cell probability \(1/2\). The cubic remainder follows as in \eqref{eq:logroot}. The linear part of \(\psi^2-\Delta\) on that cell is \(2\delta t(A S_0-B k_s S_1)\) after the sign transformation, with \(L^4\) remainder \(O(a_s^2)\). It vanishes on the other cell.

At zero perturbation the nuisance blocks of the information, \(H\) and \(\Gamma\) are diagonal. For group \(l\) their entries are respectively \(j_l/2,C_l/2\) and \(\delta^2 d_l^2/2\), where \(d_0=A,d_1=B\). Cross terms involving a nuisance block vanish by sign independence. The two leading coordinates contribute only \(O(1)\) to either trace. The matrices and the inverse information change by \(O(a_s)\) in operator norm. To see this, bound a quadratic or bilinear form in unit directions by Cauchy--Schwarz, using bounded fourth moments of projections and \(O(a_s)\) changes of smooth weights in \(L^2\). Hence
\begin{equation}\label{eq:poplog}
 \sigma_n^2\sim\mathcal V st^2,\qquad B_s=s\mathcal B+O(1+s a_s),\qquad
 K_s=s\mathcal K+O(1+s a_s).
\end{equation}
The expressions for the constants follow by inserting the diagonal entries and the gradient expansion into \eqref{eq:traces}. In particular \(\|G\|_2=O(a_s)\). The \(L^4\) bounds for \(\psi^2-\Delta\) and bounded fourth moments of unit score projections yield the standardized fourth-moment assertion.

\subsection{A quadratic approximation on the sampling scale}

Write \(\widehat F=(\mathbb P_0+\mathbb P_1)/2\). Denote by \(T_m\) the stacked active influences in \eqref{eq:logscore}, summed and divided by \(\sqrt m\) within each group. Put
\[
 D_m=\sqrt{2m}(\widehat F-F)\psi^2,\qquad
 E_m=\sqrt{2m}(\widehat F-F)f,\qquad
 b_s^2=m\sigma_n^2/2+2K_s .
\]
Here \(T_m\) has covariance \(\Sigma\) and zero cross covariance with \((D_m,E_m)\), whose covariance is that of \((\psi^2,f)\) under \(F\). The two subvectors can be dependent before taking a Gaussian limit. Taylor expansion yields
\begin{equation}\label{eq:quadpoly}
 m(\hd-\Delta)=
 \sqrt{m/2}\,D_m+2\sqrt m\,G\T T_m+
 \sqrt2\,E_m\T T_m+T_m\T H T_m+o_{L^2}(b_s).
\end{equation}

Here are explicit bounds for this expansion. The estimation error in the active coordinates is \(T_m/\sqrt m+O_K(r^{3/2}L^2)\), with norm \(O_K(\sqrt r L)\). The empirical half Hessian of the squared contrast at the truth differs from \(H\) by \(O_K(rL)\) in operator norm by entrywise concentration. Along the estimation segment each index changes by \(O_K(rL)\). Bounded derivatives and bounded empirical Gram norms on the active coordinates give the same order for the additional Hessian change. In the quadratic term of \eqref{eq:quadpoly} these substitutions cost \(O_K(mr^2 L^3)\). In the linear term the cost is \(O_K(m(a_s+\sqrt r L)r^{3/2}L^2)\). Both are \(o(b_s)\) since \(m=s^6\) and \(b_s\asymp\sqrt m\,a_s+\sqrt s\). The polynomial moment bounds after \eqref{eq:logscore} handle the exceptional events.

\paragraph{Gaussian replacement.}
We detail the normal approximation to \eqref{eq:quadpoly} since its quadratic terms can be of the same order as its linear terms. Write \((D_m/a_s,E_m,T_m)\) as a sum of \(2m\) independent centered vectors, including the respective normalizations. Each summand has Euclidean \(L^k\) norm \(O_k(\sqrt{s/m})\) for every fixed \(k\ge2\). For the first coordinate use Lipschitz continuity and the sign-sum moments. For the others use the coordinate moments and bounded information inverses. All partial sums, even with an arbitrary subset of terms replaced by independent normals with matching covariances, have norm \(O_{L^k}(\sqrt s)\). This follows coordinatewise by expansion of even moments, followed by the triangle inequality for squared coordinates.

Subtract \(B_s\) from the polynomial and divide by \(b_s\), regarding the result as a quadratic polynomial \(P\) of these normalized vectors. Its linear coefficient has bounded norm and its quadratic matrix has operator norm \(O(1/\sqrt s)\). For fixed real \(u\), the third derivative of \(\exp(\mathrm i uP(x))\) as a trilinear form is bounded by \(C_u(1+\|x\|_2/\sqrt s)^3\). The third derivative of \(P^2\) obeys the same type of bound, since it involves only products of the gradient and the constant Hessian of \(P\). Taylor-expand about the sum omitting one term. Matching the first and second moments cancels the first two orders. H\"older's inequality and the preceding moment bounds give total error \(O_u(m(s/m)^{3/2})=o(1)\) for both the characteristic function and the second moment. The mean already agrees exactly.

For the Gaussian vector, \(T_m\) is independent of \((D_m,E_m)\). The mean of the uncentered polynomial is \(B_s\). Its variance is \(m\sigma_n^2/2\) from the linear terms, \(2\tr(\Gamma\Sigma)\) from the product and \(2\tr\{(H\Sigma)^2\}\) from the final quadratic form. All cross covariances between these three parts vanish. The covariance of the normalized input vector has bounded operator norm, by the projection moment bounds. Factoring it and rotating yields the same centered normal polynomials as in Section~\ref{sec:expansion}, with sum of variances one and maximum absolute quadratic coefficient \(O(1/\sqrt s)\). The log characteristic function argument there proves a standard normal limit. Equation~\eqref{eq:poplog} allows \(B_s\) to be replaced by \(s\mathcal B\) with error \(o(b_s)\) and \(K_s\) by \(s\mathcal K\) with relative error \(o(1)\). This proves both assertions in \eqref{eq:logclt}.

\subsection{Variance estimation and the two trace corrections}

Use hats for the empirical versions of \(G,H,\Gamma\) based on the fitted predictors and pooled covariates. Form \(\widehat\Sigma\) from the two selected empirical score sandwiches as in \PH{} (17). Put \(u_s^2=a_s^2+s/m\). We have
\begin{align}
 \widehat G&=G+E_m/\sqrt{2m}+HT_m/\sqrt m+\op(u_s),\label{eq:ghatlog}\\
 \|\widehat H-H\|_{\rm op}+\|\widehat\Gamma-\Gamma\|_{\rm op}
       +\|\widehat\Sigma-\Sigma\|_{\rm op}&=\Op(rL).\label{eq:matlog}
\end{align}
For \eqref{eq:ghatlog} apply the empirical Hessian bound used in \eqref{eq:quadpoly} and the score remainder in \eqref{eq:logscore}. For \eqref{eq:matlog} at the truth the entries of each matrix before inversion or centering are averages of bounded covariate products times bounded weights, errors or squared errors. Their largest deviations are \(\Op(L)\), giving operator errors \(\Op(rL)\). Fitting changes each index by at most \(\Op(rL)\). The matrix of second moments weighted by \(1+\varepsilon^2\) has bounded operator norm on each support by the same concentration argument. This proves the bound after fitting, centering and inversion.

For clarity, if \(Z\) denotes the stack \((E_m,T_m)\), every deterministic bounded-operator-norm symmetric \(M\) obeys
\[
 Z\T M Z-\tr\{M\Cov(Z)\}=\Op(\sqrt s+s/\sqrt m).
\]
Expand over observations. The distinct-index terms have variance \(O(s)\) by the bounded sum covariance and independence, and the diagonal terms have variance \(O(s^2/m)\) by the fourth moments. Thus \eqref{eq:ghatlog}, \eqref{eq:matlog} and \(\Cov(E_m,T_m)=0\) give
\begin{align*}
 8\widehat G\T\widehat\Sigma\widehat G
 &=8G\T\Sigma G+\frac4m\tr(\Gamma\Sigma)
       +\frac8m\tr\{(H\Sigma)^2\}+\op(u_s^2).
\end{align*}
The linear cross terms with \(G\) are \(\Op(a_s/\sqrt m)=\op(u_s^2)\).

For the within-group part of \eqref{eq:17}, expand the fitted squared contrast as
\(\psi^2+2 f\T T_m/\sqrt m\) with empirical \(L^2\) remainder \(\op(u_s)\) in either group. This follows from the maximal index error and the active empirical Gram bound. The empirical variance of \(\psi^2\) differs from its population value by \(\Op(a_s^2/\sqrt m)\). The covariance vector of \(\psi^2\) with \(f\) has norm \(O(a_s)\), and the error in its empirical version has norm \(\Op(a_s\sqrt{r/m})\) by the fourth moments of the centered variables. The mixed term is therefore \(\Op(a_s/\sqrt m+a_s r/m)=\op(u_s^2)\). Applying the quadratic bound to the remaining term gives
\[
 \tfrac12\sum_l\widehat{\V}_l(\hpsi^2)
 =\V_F(\psi^2)+\frac4m\tr(\Gamma\Sigma)+\op(u_s^2).
\]
The two contributions prove \eqref{eq:log17}. For \(\eta>0\), \(s/(m\sigma_n^2)\to0\). The standardized shift is asymptotic to \(\sqrt2\,\mathcal B s^{1/2-\eta}/(\xi\sqrt{\mathcal V})\), proving \eqref{eq:logrej} and the assertion for the adaptive switch.

For \eqref{eq:logfix} one may replace \(\mathcal B\hat s,\mathcal K\hat s\) by
\[
 \widehat B_s=\tr(\widehat H\widehat\Sigma),\qquad
 \widehat K_s=\tr(\widehat\Gamma\widehat\Sigma)
               +\tr\{(\widehat H\widehat\Sigma)^2\}.
\]
Indeed \eqref{eq:matlog} bounds the differences from the population traces by \(O_p(r^2L)=o_p(1)\) in absolute value. These formulas use the selected coordinates, including both regression blocks in the contrast Hessian. They require no knowledge of \(t\) or \(k_s\). The result concerns the specified arrays. Other designs require their own remainder and selection checks.\hfill\(\square\)

\paragraph{Moving just inside the similarity null.}
The exact population root is useful for a fixed boundary statement.
We give a separate sensitivity calculation for a moving distance,
which lies outside the fixed-interior formulation on page~8 of \PH{}.
Let \(0<\eta<1/2\), choose \(0<c<\mathcal B\), and replace \(k_s\) by
\[
 k_s^\circ=\left(k_*^2-\frac{2c}{\xi^2 C_1}s^{-2\eta}\right)^{1/2}.
\]
This sequence converges to \(k_*\) and eventually lies in the interval
of \eqref{eq:logroot}. That expansion gives
\(d(k_s^\circ)-\Delta=-cs/m+O(s^2t^4)=-cs/m+o(s/m)\).
The selection bounds hold uniformly on that interval because the signal
bound uses only its positive lower endpoint. The moment bounds and
matrix perturbations above are uniform there as well. Centering
\eqref{eq:quadpoly} at \(d(k_s^\circ)\) leaves the same leading trace
and variance constants since \(k_s^\circ\to k_*\). The standard error
is \(o(s/m)\), so \(\hd-\Delta=(\mathcal B-c)s/m+\op(s/m)\).
Both the true gap below the boundary and the estimated excess above it
diverge in standard-error units, the latter in probability. Rejection
by \PH{} (11) tends to one. The gap in distance itself tends to zero.

\subsection{Identical smooth densities on a connected support}\label{sec:density}

The discrete design in Theorem~\ref{thm:logistic} admits the following continuous variant. First replace the signs \(H_j\) by independent uniforms on \([-\sqrt3,\sqrt3]\). The second moments are unchanged. The argument for \eqref{eq:logroot} uses \(\E S_l^4=3s^2+O(s)\), and the projection and symmetry arguments above still apply. This gives continuous variation of fixed size in all nuisance coordinates on \(D=1\).

Let \(\epsilon_m=\exp(-m)\) and let \(J\) have independent coordinates with smooth symmetric density proportional to \(\exp[-1/(1-u^2)]\) on \((-1,1)\), zero elsewhere. Independently in each observation use \(X+\epsilon_m J\) with probability \(1-\epsilon_m\) and \(61J\) otherwise. Generate the response at the new index. Both densities are positive on \((-61,61)^p\), with ratio exactly one. Unit projections remain uniformly sub-Gaussian. Use the minimum of \(g'\) on \([-61/4,61/4]\) for localization.

On the first event each index changes by at most \(\epsilon_m/4\). On the other event all coordinates and indices remain bounded. The changes in \(d(k)\) and its derivative are uniformly \(O(\epsilon_m)\). Solving again for the root changes it by \(O(\epsilon_m/(st^2))\). Each fixed-order moment used above changes by at most a polynomial in \(m\) times \(\epsilon_m\), even after standardization, since \(p\le5m\), \(1/t=O(\sqrt m)\) and the information eigenvalues remain bounded below. This proves the same expansions and selection by the preceding bounds. There is no uniform lower bound on the individual densities.

\newpage
\subsection{Checking a finite global logistic solution}\label{sec:certificate}

For a candidate \(b\) let \(z_i=X_i\T b\), \(M=\max_i|z_i|+\max_i\|X_i\|_\infty/4\). Every feasible displacement \(v\) has \(|X_i\T v|\le M\). The derivative of \(\log g'(z)\) has absolute value at most one. Integrating the Hessian of the Bernoulli loss thus bounds its Taylor remainder below by
\[
 \min_i g'(z_i)\,\frac{M-1+\exp(-M)}{M^2}\,\mathbb P(X\T v)^2 .
\]
Let \(\ell_{\min},\ell_{\max}\) bound the sample Gram spectrum. For the finite cell designs one may multiply the population bounds by the smallest and largest ratios of observed to population frequencies. Define
\[
 c=2\ell_{\min}\min_i g'(z_i)(M-1+\exp(-M))/M^2-1/(3.7-1).
\]
If \(c>0\), the active magnitudes exceed \(3.7\lambda\) and all inactive scores are below \(\lambda\) in magnitude, weak convexity gives an upper bound \(e=2\|\nabla_S\ell_m(b)\|_2/c\) on the distance of any global minimizer from \(b\). We check \(e<\lambda\), feasibility with \(\ell_1\) slack \(>\sqrt p\,e\), active slack \(>e\), and inactive score slack \(>\ell_{\max} e/4\). The last inequality uses \(g'\le1/4\). Stationarity then precludes any new nonzero coordinate in that neighborhood. Strict convexity on the retained coordinates ensures uniqueness. Across the evaluation trials the smallest \(c\) exceeded \(0.67\), and every numerical radius was below \(10^{-11}\). These are floating-point checks of the deterministic inequalities.

For the Gaussian reference, let \(w\sim\Ga(0,\Sigma)\). Given \(w\), draw a normal variable with mean \(2\sqrt m\,G\T w+w\T H w\) and variance
\[
 \frac m2\V_F(\psi^2)+2\sqrt m\,\Cov_F(\psi^2,f)\,w+2w\T\Gamma w,
\]
with the covariance written as a row vector and \(f=\psi\nabla\psi\) as in \eqref{eq:traces}. This integrates the design fluctuations in \eqref{eq:quadpoly}. The critical values for \(m(\hd-\Delta)\) were \(3.509864,21.286842,39.023572\) in Table~\ref{tab:binary} order.

\FloatBarrier
\begingroup
\fontsize{9.5pt}{11.3pt}\selectfont

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2.5pt plus .5pt}
\bibitem{cq}
Chen, S. X. and Qin, Y.-L. (2010).
A two-sample test for high-dimensional data with applications to gene-set testing.
\emph{Annals of Statistics} 38, 808--835. \doi{10.1214/09-AOS716}.

\bibitem{fanli}
Fan, J. and Li, R. (2001).
Variable selection via nonconcave penalized likelihood and its oracle properties.
\emph{Journal of the American Statistical Association} 96, 1348--1360. \doi{10.1198/016214501753382273}.

\bibitem{fanpeng}
Fan, J. and Peng, H. (2004).
Nonconcave penalized likelihood with a diverging number of parameters.
\emph{Annals of Statistics} 32, 928--961. \doi{10.1214/009053604000000256}. \arx{math/0406466}.

\bibitem{feller}
Feller, W. (1971).
\emph{An Introduction to Probability Theory and Its Applications}, Vol.~II, 2nd ed.
Wiley, New York.

\bibitem{hoeffding}
Hoeffding, W. (1956).
On the distribution of the number of successes in independent trials.
\emph{Annals of Mathematical Statistics} 27, 713--721. \doi{10.1214/aoms/1177728178}.

\bibitem{lm}
Laurent, B. and Massart, P. (2000).
Adaptive estimation of a quadratic functional by model selection.
\emph{Annals of Statistics} 28, 1302--1338. \doi{10.1214/aos/1015957395}.

\bibitem{peng}
Peng, Y., Huang, J., Tan, F. and Zhu, L. (2026).
Adaptive two-sample testing for regression discrepancy and model misspecification in high dimensions.
\arx{2611.28892v1}.

\bibitem{potscher}
P\"otscher, B. M. and Leeb, H. (2009).
On the distribution of penalized maximum likelihood estimators: The LASSO, SCAD, and thresholding.
\emph{Journal of Multivariate Analysis} 100, 2065--2082.
\doi{10.1016/j.jmva.2009.06.010}. \arx{0711.0660}.

\bibitem{gaussianbook}
Wainwright, M. J. (2019).
\emph{High-Dimensional Statistics: A Non-Asymptotic Viewpoint}.
Cambridge University Press.
\end{thebibliography}
\end{document}